\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[a4paper, hmargin=30mm, vmargin=33mm]{geometry}

\usepackage[normalem]{ulem}
\usepackage{color}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{booktabs}
\usepackage{amsthm}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={On Volume-Decreasing Maps to Negatively Curved Manifolds},pdfauthor={Stephen McCormick}}

\usepackage{enumitem}
\usepackage{tikz}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem*{thmnonumber}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\usepackage{setspace}
\newcommand{\R}{\mathbb{R}}

\newcommand{\scal}{\mathrm{scal}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}

\usepackage{microtype}
\numberwithin{equation}{section}

\newcommand{\cof}{\operatorname{cof}}
\newcommand{\Vol}{\operatorname{Vol}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\Hess}{\operatorname{Hess}}

\newcommand{\A}{\mathcal A}

\newcommand{\K}{\mathcal K}
\newcommand{\Lc}{\mathcal L}
\newcommand{\Vc}{\mathcal V}
\newcommand{\Vmin}{\mathcal V_{\min}}
\def\Xint#1{\mathchoice
{\XXint\displaystyle\textstyle{#1}}%
{\XXint\textstyle\scriptstyle{#1}}%
{\XXint\scriptstyle\scriptscriptstyle{#1}}%
{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}%
\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$ }
\vcenter{\hbox{$#2#3$ }}\kern-.6\wd0}}
\newcommand{\avint}{\,\Xint-}

\title[On Volume-Decreasing Maps to Negatively Curved Manifolds]{On Volume-Decreasing Maps\\ to Negatively Curved Manifolds}

\author[S. McCormick]{Stephen McCormick$^*$}
\address{Division of Mathematical Sciences \\
	Lule{\aa} University of Technology \\
	971 87 Lule\aa \\
	Sweden}
\email{stephen.mccormick@ltu.se}

\begin{document}
\begin{abstract}
We prove a conjecture of Gromov on scalar curvature and volume-decreasing maps, which implies that Schoen's volume comparison conjecture holds in all dimensions. Specifically, every continuous map from a closed connected Riemannian manifold of dimension $n\geq3$ with scalar curvature at least $-n(n-1)$ to a complete Riemannian manifold with sectional curvature at most $-1$ is homotopic either to a strictly volume-decreasing smooth map or to a totally geodesic isometric immersion. In particular, a hyperbolic metric on a closed manifold is, up to isometry, the unique metric of least volume among those with scalar curvature at least $-n(n-1)$. We also show that an Einstein metric on a closed manifold with nonpositive sectional curvature and negative scalar curvature has the least volume among all metrics with at least the same scalar curvature. The proof uses a modified harmonic map equation, chosen so that the scalar curvature appears in the Bochner formula.
\end{abstract}

\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\maketitle
\footnotetext[1]{I am referred to as ``the author" in this text where I am cited, but as mentioned in the AI Disclosure, this term should be understood in the loosest of senses.}
\renewcommand{\thefootnote}{\arabic{footnote}}

\vspace{-7mm}

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{AI Disclosure}
The main results here were found by simply asking ChatGPT Astra 6.3 on the day it was released if it could prove Schoen's volume comparison conjecture. It turns out that the answer was not only yes, but with limited additional probing it was able to strengthen the result to what is presented here. In light of this, I thought it to be a good opportunity to try to understand mathematical formalisation in Lean, which appears to have been successful. That is, the main results here have been Lean verified (see below for details).

Although it's been very exciting to work through the proofs with the intention to write them up carefully, it also has felt like being part of a strange race to see who is the first to do so and take credit for what was so readily found by simply asking AI to solve an open conjecture. Ultimately, I have decided that trying to race through this process is not healthy for mathematics, nor myself for that matter. So I post this draft with the Lean formalisation, making no claim to priority or ownership of the mathematics contained here. In fact, when doing a final check before posting this online, I came across a repository where it appears to be claimed already anyway \cite{Nifa2026}.

The text presented here is written almost entirely by Claude Opus 5.6, while working interactively with it in the Visual Studio Code environment, and in its current form is not intended for a journal. It has been rewritten many times and heavily edited based on my input and direction to try to make it easy to read and understand, but ultimately it is machine generated text presenting machine discovered results. 

From both the formalisation and my (admittedly incomplete) understanding of the proof, I believe the results to be correct and I have done my best to ensure appropriate credit is given for the ideas. I will continue to work on understanding all the details because this is a problem I am very much interested in, and I do intend on taking the time to eventually turn this draft into a more human exposition of the proofs. However, I welcome other expositions of the same results as none of the mathematical ideas here are my own.

\subsection*{Lean Formalisation}
The main results of this article have been verified in Lean~4, and the full Lean formalisation is available on GitHub at \url{https://github.com/quasilocal/gromov-volume-lean}.  This was of course entirely done by the AI tools mentioned above, predominantly by ChatGPT Astra 6.3.

The following statements have been verified, under the same hypotheses as in this article:
\begin{itemize}
\item Theorem~\ref{thm-main}, including the characterisation of equality and the statement that the immersion attains the infimum.
\item The statement after Theorem~\ref{thm-main} that $F$ is homotopic to a strictly volume-decreasing map unless it is homotopic to a totally geodesic isometric immersion, and the inequality for the volume of the image as conjectured by Gromov, for closed domains of dimension at least three and Riemannian targets.
\item Corollaries~\ref{cor-degree} and~\ref{cor-schoen}, including the characterisations of equality.
\item Theorem~\ref{thm-einstein}, including the condition on $\Ric_g$ in the case of equality, the inequality for the degree, and the resulting volume comparison for metrics on a closed manifold.
\item Corollary~\ref{cor-integral}, the equality \eqref{eq-pointwise}, and the inequality \eqref{eq-main} for $n=2$.
\item The values of the Yamabe invariant in Section~\ref{sec-yamabe} for manifolds with the hyperbolic and Einstein metrics considered there, and the statements about the conformal classes that attain them.
\end{itemize}

The formal proof does not assume any of the results that are cited in this article, and it uses only the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}). It consists of 3,057 files, written for Lean~4.37.0-rc2 and Mathlib, all of which have been checked by Lean's kernel.

However, the formal proof is not the proof given here in every step. It uses different arguments in place of the theorem of Evans and Krylov in Section~\ref{sec-evans-krylov}, for the Einstein condition in Section~\ref{sec-einstein-condition}, for the two corollaries in Section~\ref{sec-degree-schoen}, for the regularity of the limit map in Section~\ref{sec-rigidity}, for the converse in Section~\ref{sec-converse}, and for \eqref{eq-pointwise}, the Yamabe invariant and Corollary~\ref{cor-integral} in Section~\ref{sec-corollaries}. In these places Lean confirms the result, but not the proof that is given here. In the rest of the proof the argument is essentially the same, with differences in some of the steps. The applications to hypersurfaces in $M\times S^1$ and to connected sums, the examples of the torus after Theorem~\ref{thm-main} and of the Dehn twist in Section~\ref{sec-surfaces}, and the remarks that are not used in the proofs have not been verified in Lean.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\enlargethispage{3\baselineskip}
\tableofcontents

\newpage

\section{Introduction}\label{sec-intro}

Schoen's volume comparison conjecture \cite{Schoen1989} states that a hyperbolic metric on a closed manifold has the least volume among all metrics on that manifold whose scalar curvature is at least that of the hyperbolic metric. Gromov formulated a more general conjecture (Conjecture~90 in Section~28 of \cite{Gromov2017}), which says that every continuous map from a compact Riemannian manifold $N^n$ with scalar curvature at least $-n(n-1)$ to a complete manifold with sectional curvature at most $-1$ is homotopic to a map whose image has at most the volume of $N$. Schoen's conjecture is the case of the identity map, since every map homotopic to it is onto. In this article, we prove Gromov's conjecture for closed manifolds $N$ of dimension at least three, and with it Schoen's conjecture.

To state the result, let $(N^n,g)$ be a closed connected Riemannian manifold and $(M^m,h)$ a complete connected Riemannian manifold. For a smooth map $f:N\to M$, we define the volume stretch of $f$ to be the factor by which $df$ multiplies $n$-dimensional volume. That is, it is given by $\left(\det\left((df)^*df\right)\right)^{1/2}$, where $(df)^*$ is the adjoint of $df$ with respect to $g$ and $h$, and when $m=n$ it is simply $|\det(df)|$ in orthonormal bases. We then define the volume of $f$ to be the integral of its volume stretch,
\begin{equation*}
\Vc(f)=\int_N\left(\det\left((df)^*df\right)\right)^{1/2}dV_g.
\end{equation*}
In other words, $\Vc(f)$ is the $n$-dimensional volume of the image $f(N)$, where each point is counted as many times as it has preimages. If $f$ is an immersion, then $\Vc(f)$ is the volume of $N$ with respect to the metric $f^*h$.

For a continuous map $F:N\to M$, we put
\begin{equation}\label{eq-V}
\Vmin(F)=\inf\left\{\Vc(f):f\text{ smooth and homotopic to }F\right\}.
\end{equation}
Note that neither $\Vc(f)$ nor $\Vmin(F)$ depends on $g$.

\begin{thm}\label{thm-main}
Let $(N^n,g)$ be a closed connected Riemannian manifold, $n\geq3$, with
\begin{equation}\label{eq-scal-bound}
\scal_g\geq-n(n-1),
\end{equation}
and let $(M^m,h)$ be a complete connected Riemannian manifold with sectional curvature $K_h\leq-1$. Then every continuous map $F:N\to M$ satisfies
\begin{equation}\label{eq-main}
\Vmin(F)\leq\Vol_g(N),
\end{equation}
and equality holds if and only if $g$ has sectional curvature $-1$ and $F$ is homotopic to a totally geodesic isometric immersion. In that case the immersion attains the infimum in \eqref{eq-V}.
\end{thm}

In particular, $F$ is always homotopic to a smooth map $f$ with $\Vc(f)\leq\Vol_g(N)$. Furthermore, by reparametrising $N$ we can choose $f$ to be strictly volume-decreasing, that is, with volume stretch less than one everywhere, unless $F$ is homotopic to a totally geodesic isometric immersion.

Note that we make no assumption on the orientability of $N$ or $M$, on the dimension $m$, on the compactness of $M$ or on the degree of $F$. We also do not assume that $N$ is spin, or any bound on the Ricci or sectional curvature of $g$.

Recall that Gromov stated his conjecture for the volume of the image. He also allowed $M$ to be an Alexandrov space, and conjectured that the inequality can be made strict unless $g$ has constant negative curvature and $F$ is homotopic to a locally isometric map. By the area formula (see Theorem~3.2.3 of \cite{Federer1969}), the volume of the image of $f$ is at most $\Vc(f)$, and therefore Theorem~\ref{thm-main} implies the conjecture when $N$ is closed with $n\geq3$ and $M$ is a Riemannian manifold. Note that the two volumes are different in general, for example when $f:N\to M$ is a double covering, in which case $\Vc(f)$ is twice the volume of the image. Gromov notes that his conjecture also generalises Mostow's rigidity theorem, and that when $N$ and $M$ both have constant curvature $-1$ it follows by evaluating the simplicial volume of $N$.

When the inequality \eqref{eq-main} is strict, the infimum need not be attained. For example, let $g$ be a flat metric on the torus $N=T^n$, and let $M=\R\times T^n$ with the hyperbolic metric $h=dt^2+e^{-2t}g$. The volume of the inclusion $x\mapsto(t,x)$ is $e^{-nt}\Vol_g(N)$, which tends to zero as $t\to\infty$, but no map homotopic to these inclusions has volume zero since its composition with the projection to $T^n$ has degree one.

For maps between closed oriented manifolds of the same dimension, the degree counts the preimages of a regular value with signs, so $\Vc(f)$ is at least $|\deg f|$ times the volume of the target, and we obtain the following.

\begin{cor}\label{cor-degree}
Let $(N^n,g)$ and $(M^m,h)$ be as in Theorem~\ref{thm-main}, and suppose in addition that $M$ is closed, $m=n$, and $N$ and $M$ are oriented. Then every continuous map $F:N\to M$ satisfies
\begin{equation}\label{eq-degree}
\Vol_g(N)\geq|\deg F|\,\Vol_h(M),
\end{equation}
and equality holds if and only if $F$ is homotopic to a Riemannian covering map from $(N,g)$ to $(M,h)$. In that case $g$ and $h$ have sectional curvature $-1$.
\end{cor}

For two metrics on the same manifold we can take $F$ to be the identity map, and in this case we do not need an orientation.

\begin{cor}\label{cor-schoen}
Let $M^n$ be a closed connected manifold, $n\geq3$, and let $g$ and $h$ be Riemannian metrics on $M$ with $\scal_g\geq-n(n-1)$ and $K_h\leq-1$. Then
\begin{equation}\label{eq-schoen}
\Vol_g(M)\geq\Vol_h(M),
\end{equation}
and equality holds if and only if $g=\psi^*h$ for a diffeomorphism $\psi$ of $M$ homotopic to the identity. In that case $g$ and $h$ have sectional curvature $-1$.
\end{cor}

Taking $h$ to be a hyperbolic metric $\mathring g$, we obtain Schoen's conjecture \cite{Schoen1989} (see also \cite{Yuan2021,McCormick2026}). For $n=2$, \eqref{eq-schoen} follows directly from Gauss--Bonnet (without rigidity since hyperbolic metrics on a surface are not unique). For $n=3$, Schoen's conjecture is known to follow from Perelman's resolution of the Geometrisation Conjecture \cite{Perelman2002,Perelman2003} (see, for example, Anderson \cite{Anderson2006} and Agol, Storm and Thurston \cite{AgolStormThurston2007}). In this article, we establish the remaining cases $n\geq4$. We remark that Besson, Courtois and Gallot \cite{BCG1991} proved the conjecture for metrics that are $C^2$-close to $\mathring g$, and Yuan \cite{Yuan2021} recovered this as a special case of volume comparison near strictly stable Einstein metrics. More recently, Deng \cite{Deng2025} treated locally conformally flat metrics on closed oriented hyperbolic $4$-manifolds.

Deng also asked whether the volume bound still holds for metrics on a manifold $N$ that has a map of nonzero degree to a hyperbolic manifold (Question~4.12 of \cite{Deng2025}), and by Corollary~\ref{cor-degree} this is the case. Similarly, Chen and Jin \cite{ChenJin2026} asked for a sharp lower bound for the volume of hypersurfaces in $M\times S^1$, which we obtain from Corollary~\ref{cor-degree} for $n\leq10$.

If we replace \eqref{eq-scal-bound} with the stronger assumption $\Ric_g\geq-(n-1)g$, then the inequality \eqref{eq-main} and both corollaries are due to Besson, Courtois and Gallot. For Schoen's conjecture one can use their entropy rigidity theorem \cite{BCG1995}. The volume entropy of $g$ is the exponential growth rate of the volume of balls in the universal cover, and under this assumption it is at most $n-1$ by the Bishop--Gromov inequality. For maps, their real Schwarz lemma \cite{BCG1999} says that when $3\leq n\leq m$, every continuous map from $N$ to $M$ can be deformed to $C^1$ maps $f_\varepsilon$, $\varepsilon\to0$, that increase the volume of every measurable set by at most a factor $1+\varepsilon$ (see Theorem~1.3 of \cite{Gallot1998}). However, a lower bound on the scalar curvature does not control the volume entropy, even for $n=3$ \cite{KazarasSongXu2025}, so this route is not available here.

If $M$ has the same dimension as $N$ and $h$ is Einstein, then our proof of \eqref{eq-main} only requires that $h$ has nonpositive sectional curvature.

\begin{thm}\label{thm-einstein}
Let $(N^n,g)$ be as in Theorem~\ref{thm-main}, and let $(M^n,h)$ be a complete connected Riemannian manifold of the same dimension with
\begin{equation}\label{eq-einstein-target}
K_h\leq0\qquad\text{and}\qquad\Ric_h=-(n-1)h.
\end{equation}
Then every continuous map $F:N\to M$ satisfies $\Vmin(F)\leq\Vol_g(N)$, and if equality holds then $\Ric_g=-(n-1)g$. In particular, if $M$ is closed and $N$ and $M$ are oriented, then $\Vol_g(N)\geq|\deg F|\,\Vol_h(M)$.
\end{thm}

Taking $F$ to be the identity map of a closed manifold $M$, we see that $h$ has the least volume among all metrics on $M$ whose scalar curvature is at least that of $h$ (if $M$ is not orientable, we apply this to its orientation double cover). For example, this is the case for every closed locally symmetric space of noncompact type, once the metric is scaled on each factor so that it satisfies \eqref{eq-einstein-target}. These include complex hyperbolic manifolds, quotients of $\mathrm{SL}(k,\R)/\mathrm{SO}(k)$ and products of hyperbolic surfaces. Dai, Wang and Wei \cite{DaiWangWei2007} suggested that Schoen's conjecture should extend to locally symmetric spaces of negative curvature, and in dimension four LeBrun \cite{LeBrun1995} used Seiberg--Witten theory to prove that every K\"ahler--Einstein metric with negative scalar curvature has the least volume in this sense.

Note that $h$ need not be the only metric of least volume, since a product of two hyperbolic surfaces can be deformed by changing the hyperbolic metrics on the factors. Furthermore, the condition $K_h\leq0$ cannot simply be omitted. Indeed, Petean \cite{Petean2000} showed that a closed simply connected manifold of dimension at least five has metrics of arbitrarily small volume with scalar curvature at least $-n(n-1)$, and some of these manifolds also carry Einstein metrics with negative scalar curvature (see \cite{DaiWangWei2007}).

The idea of the proof is easiest to see when $F$ is the identity map and the two metrics are conformal, say $h=e^{2w}g$. In this case the formula for the scalar curvature of a conformal metric and the maximum principle imply that $w\leq0$, and therefore $dV_h\leq dV_g$ everywhere. For a general map, the volume stretch takes the place of the conformal factor.

To find a map to which a similar argument applies, we solve a modified harmonic map equation in the homotopy class of $F$. For a map $f$ with polar decomposition $df=UP$, the volume stretch is $\det P$, and we prove a Bochner formula that relates it to the scalar curvature of $g$, up to terms that contain the divergence of $U$. The equation is chosen so that for its solutions this formula leads to a lower bound for the Laplacian of a function of $P$, and the maximum principle then shows that the volume stretch of a solution is at most one, up to an arbitrarily small error. Most of the article is concerned with the existence of solutions, for which the main step is a Liouville theorem for maps from $\R^n$ to $\R^m$.

The article is organised as follows. In Section~\ref{sec-strategy} we describe the strategy of the proof in more detail. In Section~\ref{sec-setup} we prove the Bochner formula and derive the equation from it, which we call the polar equation. In Section~\ref{sec-volume} we prove the volume comparison, assuming that solutions exist. The proof of existence takes up Sections~\ref{sec-centre}--\ref{sec-hessian}. In Section~\ref{sec-centre} we show that the polar equation is elliptic. Section~\ref{sec-existence} contains the continuation argument and the bound on the second derivatives, assuming the Liouville theorem, which we prove in Sections~\ref{sec-liouville} and~\ref{sec-hessian}. In Section~\ref{sec-equality} we consider the case of equality and prove the two corollaries, and Section~\ref{sec-corollaries} contains some further consequences and questions.

%\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
%\section*{Acknowledgements}
%The author is supported by the Olle Engkvist Foundation (239-0644), the Magnus Bergvall Foundation, and foundations managed by the Royal Swedish Academy of Sciences.

%\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\section{Strategy of the proof}\label{sec-strategy}

To prove \eqref{eq-main} it is enough to find a map homotopic to $F$ whose volume stretch is at most one, or at most one on average up to an arbitrarily small error. The results of Besson, Courtois and Gallot are proved in this way, with maps whose volume stretch is bounded in terms of the volume entropy of $g$, and a comparison with a model space through the volume and area stretch of a map is also the basis of the isoperimetric comparison theorem of Bray and Morgan \cite{BrayMorgan2002}. The question is how a lower bound on the scalar curvature can control the volume stretch of a map.

This is well known when $f$ is the identity map and the two metrics are conformal, say $h=e^{2w}g$. The standard formula for the scalar curvature is then
\begin{equation}\label{eq-conformal-model}
e^{2w}\scal_h=\scal_g-2(n-1)\Delta w-(n-1)(n-2)|\nabla w|^2.
\end{equation}
At a maximum of $w$ this implies
\begin{equation*}
-n(n-1)\leq\scal_g\leq e^{2w}\scal_h\leq-n(n-1)e^{2w},
\end{equation*}
and therefore $w\leq0$ everywhere. In particular $dV_h=e^{nw}dV_g\leq dV_g$, and the volume comparison follows directly from the maximum principle.

We would like to make the same argument for a general map. Suppose for the moment that $f$ is an immersion, so that $\bar g=f^*h$ is a second metric on $N$. In place of the conformal factor we write
\begin{equation*}
\bar g_{ij}=g_{kl}P^k{}_iP^l{}_j,
\end{equation*}
where $P$ is symmetric and positive definite with respect to $g$, and in the conformal case we simply have $P=e^w\Id$. At each point, $df$ maps the unit sphere of $g$ onto an ellipsoid, and the lengths $s_1,\ldots,s_n$ of its semi-axes are the eigenvalues of $P$. In particular, the volume stretch of $f$ is $\det P$.

To find the analogue of \eqref{eq-conformal-model}, we write $df=UP$ for the polar decomposition of $df$ and $U_1,\ldots,U_n$ for the images under $U$ of the coordinate vector fields on $N$. These satisfy $\langle U_i,U_j\rangle=g_{ij}$, which is the reason for working with $U$ and not with $df$. In the usual Bochner formula one commutes covariant derivatives of $df$ and contracts with $df$, and the Ricci curvature of $g$ is then contracted with $\bar g$. If we do the same with $U$, then the Ricci curvature is contracted with $g$ instead, which gives the scalar curvature. More precisely, we show that
\begin{equation}\label{eq-intro-scal}
\scal_g+2\,\mathrm{div}(Z)-|\mathrm{div}(U)|^2=\sum_{a\neq b}s_as_bK_h(v_a,v_b)-\langle\nabla_iU_j,\nabla^jU^i\rangle,
\end{equation}
where $Z_i=\langle U_i,\mathrm{div}(U)\rangle$ and $v_1,\ldots,v_n$ are unit vectors along the axes of the ellipsoid.

The contraction $\langle\nabla_iU_j,\nabla^jU^i\rangle$ is nonnegative, although this is not obvious, and by the arithmetic--geometric mean inequality the sum is at most $-n(n-1)(\det P)^{2/n}$. That is, \eqref{eq-intro-scal} relates the scalar curvature of $g$ to the volume stretch of $f$, up to the terms involving $\mathrm{div}(U)$.

Note that, to first order in $g-\bar g$, $-2Z$ has the same form as the integrand of the ADM mass, with $\bar g$ as the background metric.

In the conformal case we have $Z=-(n-1)\nabla w$, and \eqref{eq-intro-scal} becomes
\begin{equation*}
\scal_g+2\,\mathrm{div}(Z)-\frac{n-2}{n-1}|Z|^2=e^{2w}\scal_h.
\end{equation*}
The left-hand side is the quantity that appears in the positive mass theorem for a metric and a vector field in \cite{McCormick2026X}. There the key is to multiply it by $\varphi^2$ for a positive function $\varphi$ and to integrate by parts, so that the terms containing $\nabla\varphi$ and the vector field combine to a square. The same can be done with \eqref{eq-intro-scal} for a general immersion $f$, and writing $\rho=\varphi^2$ we obtain
\begin{align}
\int_N\left(4|\nabla\varphi|^2+\scal_g\varphi^2\right)dV_g={}&\int_N\frac1\rho\left|\mathrm{div}(\rho U)\right|^2dV_g\nonumber\\
&+\int_N\rho\left(\sum_{a\neq b}s_as_bK_h(v_a,v_b)-\langle\nabla_iU_j,\nabla^jU^i\rangle\right)dV_g.\label{eq-intro-square}
\end{align}
By the above, the last integral is at most $-n(n-1)\int_N\rho\,(\det P)^{2/n}\,dV_g$, which is the kind of bound that we are looking for, and the only term on the right-hand side with the wrong sign is the square. In the formula for the mass the square has a good sign, and in the case of equality it vanishes, which means that the vector field is a multiple of $\nabla\log\varphi$.

Here we are free to choose $f$ in its homotopy class, and we would like to choose it so that the square vanishes. We take $\rho=\det P$, since its integral is the volume of $f$, and suppose that $f$ solves the equation
\begin{equation*}
\mathrm{div}\left(\det(P)U\right)=0.
\end{equation*}
From \eqref{eq-intro-square} and the lower bound for the scalar curvature of $g$, we then have
\begin{equation*}
\int_N(\det P)^{1+2/n}\,dV_g\leq\int_N\det P\,dV_g,
\end{equation*}
and by H\"older's inequality the volume of $f$ is at most $\Vol_g(N)$.

For such a map we even have $\det P\leq1$ at every point, as in the conformal case.

To see this, we put $u=-\log\det P$. The equation then says that $\mathrm{div}(U)=U\nabla u$. In particular $Z=\nabla u$ is a gradient, so its divergence is a Laplacian, and \eqref{eq-intro-scal} implies
\begin{equation*}
\scal_g+2\Delta u-|\nabla u|^2\leq-n(n-1)(\det P)^{2/n}.
\end{equation*}
At a minimum of $u$ the left-hand side is at least $-n(n-1)$, and therefore $\det P\leq1$ everywhere.

The left-hand side of this differential inequality is Perelman's scalar curvature of $g$ with the weight $e^{-u}dV_g$ \cite{Perelman2002}, which here is simply the volume element of $\bar g$. Similarly, the left-hand side of \eqref{eq-intro-square} is Perelman's $\mathcal F$-functional with the weight $\varphi^2dV_g$. The argument is reminiscent of the volume form version of the Schwarz lemma for holomorphic maps between K\"ahler manifolds of the same dimension \cite{Lu1968,Yau1978}, where the required differential inequality holds automatically.

Unfortunately, the equation $\mathrm{div}(\det(P)U)=0$ is degenerate, and there may be no immersion homotopic to $F$ at all. We therefore replace it by
\begin{equation}\label{eq-intro-flux}
\mathrm{div}\left(df+t\,b(\det P)U\right)=0,
\end{equation}
where $t\geq0$ is a constant and $b$ is a fixed smooth convex function with $b=0$ on $[0,\frac14]$ and $b(1)=1$. Near the set where $df$ loses rank the second term vanishes and this is simply the harmonic map equation $\mathrm{div}(df)=0$.

For solutions of \eqref{eq-intro-flux}, the computation above leads to a lower bound for the Laplacian of $\tr P+t\,b(\det P)$. This bound now also contains the terms of the Bochner formula of Eells and Sampson for harmonic maps. One of these involves the Ricci curvature of $g$, and for this term we only have the lower bound $-C\tr P$ for some constant $C$, which is not enough for the maximum principle. For a real-valued function $u$ one can handle such a term by replacing the equation $\Delta u=0$ with $\Delta u=\kappa(u-u_1)$, where $u_1$ is a fixed function and $\kappa$ is a large constant. By the usual Bochner formula, the Laplacian of $|\nabla u|$ is then at least $(\kappa-C)|\nabla u|-\kappa|\nabla u_1|$, which is positive where $|\nabla u|$ is large.

We would like to do the same for maps, and here we use the curvature of $M$ a second time. If $f_1$ is a fixed smooth map homotopic to $F$, then there is a homotopy from $f$ to $f_1$ that moves each point $f(x)$ along a geodesic. We let $V(x)$ be the initial velocity of this geodesic, which for $M=\R^m$ is simply $f_1(x)-f(x)$, and we solve
\begin{equation}\label{eq-intro-polar}
\mathrm{div}\left(df+t\,b(\det P)U\right)+\kappa V=0
\end{equation}
for a constant $\kappa$ that only depends on a lower bound for the Ricci curvature of $g$. We will call \eqref{eq-intro-polar} the polar equation, after the polar decomposition of $df$.

For solutions of the polar equation, the maximum principle shows that
\begin{equation*}
\det P\leq1+\frac Ct
\end{equation*}
everywhere on $N$, where $C$ does not depend on $t$. That is, we obtain the pointwise bound of the conformal case up to an error that tends to zero as $t\to\infty$. Integrating over $N$ and letting $t\to\infty$ proves \eqref{eq-main}, and for this we do not need the maps to converge.

It remains to solve the polar equation for each $t$, which takes up most of the article. We choose $f_1$ in such a way that the equation with $t=0$ is solved by a map that we know, and then increase $t$ by a continuation argument. We count solutions modulo two instead of following a single solution, because the equation is not the Euler--Lagrange equation of a functional of $df$ and its linearisation need not be invertible. For the continuation argument we need to know that the solutions stay in a compact set as $t$ varies in a bounded interval. If $M$ is not compact, then in particular the images of the maps must not escape to infinity, and here the term $\kappa V$ is useful again, as it leads to a bound for the distance between $f$ and $f_1$.

The main difficulty is to bound the derivatives of solutions. A bound on the first derivatives follows from the maximum principle, as above. However, for a system of equations this does not by itself imply bounds on the higher derivatives. If the second derivatives were unbounded, then rescaling at the points where they are largest would produce a smooth map $f:\R^n\to\R^m$ with bounded gradient that solves
\begin{equation}\label{eq-intro-flat}
\mathrm{div}\left(Df+t\,b(\det P)U\right)=0,
\end{equation}
with respect to the Euclidean metrics, and whose second derivative at the origin is not zero. Note that the term $\kappa V$ disappears in the limit.

The central step of the article is a Liouville theorem, which says that solutions of \eqref{eq-intro-flat} on all of $\R^n$ with bounded gradient are affine, as is well known for harmonic functions. It plays the same role here as the triviality of a kernel does when one proves a coercivity estimate for a linear operator by contradiction.

The proof of the Liouville theorem uses the Bochner formula a second time. On $\R^n$ it has no curvature terms and says that the bounded function $\tr P+t\,b(\det P)$ is subharmonic, with Laplacian at least a multiple of $|\partial_iP_{kj}-\partial_jP_{ki}|^2$. Its average over the ball of radius $R$ is therefore nondecreasing in $R$, and converges as $R\to\infty$. As for other monotone quantities, the term that gives the monotonicity must then vanish in the limit. Specifically, we will conclude that the limits of the rescaled maps $x\mapsto\frac1Rf(Rx)$ as $R\to\infty$ satisfy $\partial_iP_{kj}=\partial_jP_{ki}$, and that $\tr P+t\,b(\det P)$ is constant for them. The first of these says that $P$ is the Hessian of a convex function $\varphi$, and the second is then an equation for $\varphi$ alone. The Legendre transform turns it into a convex equation, and from the theorem of Evans and Krylov we conclude that $\varphi$ is a quadratic polynomial. Once $P$ is constant, the polar equation for the limit is linear with constant coefficients, and the limit is affine by the classical Liouville theorem.

By comparing $f$ with its best affine approximation on large balls, we then show that $f$ itself is affine.

Finally, if equality holds in \eqref{eq-main}, then $g$ has the least volume among all metrics on $N$ that satisfy \eqref{eq-scal-bound}, since $\Vmin(F)$ does not depend on $g$. We can vary $g$ in the direction of any symmetric $2$-tensor if we then correct the scalar curvature by a conformal change, and from the first variation of the volume we see that $g$ is Einstein, with $\Ric_g=-(n-1)g$. For maps of nonzero degree we can then apply the rigidity theorem of Besson, Courtois and Gallot \cite{BCG1999}, and this completes the proof of Schoen's conjecture.

The rigidity theorem does not cover the remaining cases, where we instead use the maps that are constructed in \cite{BCG1999}. These send a point to a weighted centre of mass of the values of a given map, and in our case they are close to being isometric. We show that a sequence of such maps converges to a Lipschitz map whose differential is isometric almost everywhere. This map minimises $\int_N|df|^n\,dV_g$ among all maps homotopic to $F$, and we conclude from the Euler--Lagrange equation that it is smooth and harmonic, and from the Gauss equation that it is totally geodesic.

\section{The polar equation}\label{sec-setup}

In this section we derive the polar equation. We first set up the polar decomposition of $df$ and prove \eqref{eq-intro-scal}, which holds for any smooth map wherever its differential is injective. We then add the harmonic map term, which allows us to handle maps that are not immersions, choose the function $b$, and add the term that controls the Ricci curvature of $g$.

\subsection{Notation}

Throughout, $(N^n,g)$ is a closed connected Riemannian manifold, $(M^m,h)$ is a complete connected Riemannian manifold, and $f:N\to M$ is a smooth map. We assume that $m\geq n\geq2$, since if $m<n$ then $\Vc(f)=0$ for every such map and there is nothing to prove.

We use local coordinates $x^i$ on $N$ and $y^\alpha$ on $M$, with the summation convention, and write $f^\alpha=y^\alpha\circ f$. Latin indices are raised and lowered with $g$ and Greek indices with $h$. The curvature tensor is given by $\nabla_i\nabla_jV^k-\nabla_j\nabla_iV^k=R_{ij}{}^k{}_lV^l$ and the Ricci curvature by $(\Ric_g)_{jl}=R_{ij}{}^i{}_l$. We write $R^h$ for the curvature tensor of $h$ with the same convention, so that $K_h(V,W)=\langle R^h(V,W)W,V\rangle$ for orthonormal vectors $V$ and $W$. The letters $a,b,c$ are not tensor indices, but label the vectors of an orthonormal basis, with sums over them written out.

For fixed $i$, $\partial_if$ is the vector with components $\partial_if^\alpha$, tangent to $M$ at the image point. More generally, we will work with one-forms on $N$ whose values are tangent vectors to $M$ along $f$, with components $\Phi^\alpha{}_i$, and for fixed $i$ we write $\Phi_i$ for the vector with these components. We differentiate them using the Christoffel symbols of both metrics,
\begin{equation}\label{eq-pullback}
\nabla_j\Phi^\alpha{}_i=\partial_j\Phi^\alpha{}_i-\Gamma^k_{ji}\Phi^\alpha{}_k+\Gamma^\alpha_{\beta\gamma}\,\partial_jf^\beta\,\Phi^\gamma{}_i,
\end{equation}
where $\Gamma^\alpha_{\beta\gamma}$ are the Christoffel symbols of $h$ at the image point. It is straightforward to check that this is independent of the coordinates, that it satisfies the product rule with respect to $g$ and $h$, and that $\nabla_i\partial_jf=\nabla_j\partial_if$.

We put $\mathrm{div}(\Phi)=\nabla^i\Phi_i$, so that $\mathrm{div}(df)=0$ is the harmonic map equation. The inner product $\langle\cdot,\cdot\rangle$ contracts all indices with $g$ and $h$, for instance $\langle\Phi,\Psi\rangle=g^{ij}h_{\alpha\beta}\Phi^\alpha{}_i\Psi^\beta{}_j$ and $|\Phi|^2=\langle\Phi,\Phi\rangle$, while $\langle\Phi_i,\Psi_j\rangle=h_{\alpha\beta}\Phi^\alpha{}_i\Psi^\beta{}_j$.

We compare $g$ with $\bar g=f^*h$, that is, $\bar g_{ij}=\langle\partial_if,\partial_jf\rangle$. This is a Riemannian metric where $df$ is injective, and it degenerates where the rank of $df$ is less than $n$. We write it as
\begin{equation}\label{eq-B}
\bar g_{ij}=g_{kl}P^k{}_iP^l{}_j,
\end{equation}
where $P_{ij}=g_{ik}P^k{}_j$ is symmetric and nonnegative, which determines $P$ uniquely. That is, $P^i{}_jP^j{}_k=g^{ij}\bar g_{jk}$, or $P^2=(df)^*df$. At each point there is an orthonormal basis $e_1,\ldots,e_n$ for $g$ with $Pe_a=s_ae_a$ and $s_a\geq0$, for which $df(e_a)=s_av_a$ with orthonormal vectors $v_1,\ldots,v_n$ tangent to $M$. We put
\begin{equation*}
\tau=\tr P=\sum_as_a,\qquad\sigma_2(P)=\sum_{a<b}s_as_b.
\end{equation*}
In other words, $\tau$ is the sum of the singular values of $df$, their product $\det P=s_1\cdots s_n$ is the volume stretch of $f$, and $\Vc(f)=\int_N\det P\,dV_g$.

On the open set $N^*=\{\det P>0\}$ we put $U=df\,P^{-1}$, that is, $U^\alpha{}_i=\partial_kf^\alpha(P^{-1})^k{}_i$. Then $\partial_if=U_kP^k{}_i$, which is the polar decomposition of $df$, and by \eqref{eq-B} the vectors $U_i$ satisfy
\begin{equation}\label{eq-U-isometry}
\langle U_i,U_j\rangle=g_{ij}.
\end{equation}
That is, $U$ maps each $T_xN$ isometrically onto the image of $df$ in $T_{f(x)}M$, and in the bases above it maps $e_a$ to $v_a$.

\subsection{The scalar curvature identity}

We now prove \eqref{eq-intro-scal}, where the curvature of $h$ will appear through the quantity
\begin{equation}\label{eq-K}
\K=-\sum_{a\neq b}s_as_bK_h(v_a,v_b).
\end{equation}
Each product $s_as_b$ is the factor by which $df$ multiplies area in the plane spanned by $e_a$ and $e_b$. If $K_h\leq-1$ then $\K\geq2\sigma_2(P)$, with equality if $h$ is hyperbolic.

The same products appear in Llarull's theorem for the sphere \cite{Llarull1998}. The polar decomposition and the sum of the singular values are also used in the spinorial arguments of Cecchini, Hirsch and Zeidler \cite{CecchiniHirschZeidler2024}.

\begin{lem}\label{lem-identity}
Let $f:N\to M$ be a smooth map and put $Z_i=\langle U_i,\mathrm{div}(U)\rangle$. On $N^*$ we have
\begin{equation}\label{eq-connection}
\scal_g+2\,\mathrm{div}(Z)-|\mathrm{div}(U)|^2=-\K-\langle\nabla_iU_j,\nabla^jU^i\rangle,
\end{equation}
and $\langle\nabla_iU_j,\nabla^jU^i\rangle\geq0$.
\end{lem}

Note that $U_kZ^k$ is the component of $\mathrm{div}(U)$ tangential to the image of $df$, and that $\mathrm{div}(U)$ plays the role for $\int_N\tau\,dV_g$ that the tension field $\mathrm{div}(df)$ plays for the energy, since the derivative of $\tau$ with respect to $df$ is $U$. For a real-valued function $u$, the sum of the singular values of $du$ is $|\nabla u|$, with derivative $\nabla u/|\nabla u|$, so that $\int_N\tau\,dV_g$ is the analogue of the total variation and $\mathrm{div}(U)=0$ is the analogue of the $1$-Laplace equation $\mathrm{div}\left(\nabla u/|\nabla u|\right)=0$.

Before we prove Lemma~\ref{lem-identity}, we check it in the conformal case of Section~\ref{sec-strategy}, where $f$ is the identity and $h=e^{2w}g$. Here $P=e^w\Id$, $U=e^{-w}\Id$ and $\K=-e^{2w}\scal_h$. The formula for the change of the Christoffel symbols under a conformal transformation gives
\begin{equation*}
\nabla_iU^k{}_j=e^{-w}\left(\delta^k_i\nabla_jw-g_{ij}\nabla^kw\right),
\end{equation*}
and from this one can quickly check that $Z=-(n-1)\nabla w$, $|\mathrm{div}(U)|^2=(n-1)^2|\nabla w|^2$ and $\langle\nabla_iU_j,\nabla^jU^i\rangle=(n-1)|\nabla w|^2$. That is, in this case \eqref{eq-connection} is exactly the conformal change formula \eqref{eq-conformal-model}.

\begin{proof}
We compute the commutator of two covariant derivatives of $U$ and contract with $U$. From \eqref{eq-pullback} we obtain
\begin{equation*}
\nabla_i\nabla_jU^j-\nabla_j\nabla_iU^j=R^h(\partial_if,\partial_jf)U^j-(\Ric_g)_{ik}U^k.
\end{equation*}
When we take the inner product with $U^i$, the last term contributes $-(\Ric_g)_{ik}g^{ik}=-\scal_g$ by \eqref{eq-U-isometry}. Evaluating the other term on the right-hand side in the bases $e_a$ and $v_a$, we see that it contributes
\begin{equation*}
\sum_{a,b}\langle R^h(s_av_a,s_bv_b)v_b,v_a\rangle=\sum_{a\neq b}s_as_bK_h(v_a,v_b)=-\K.
\end{equation*}
For the left-hand side, note that differentiating \eqref{eq-U-isometry} and taking a trace gives $\langle U^i,\nabla_iU^j\rangle=-Z^j$. By the product rule we then have
\begin{align*}
\langle U^i,\nabla_i\nabla_jU^j\rangle&=\nabla_i\langle U^i,\mathrm{div}(U)\rangle-\langle\nabla_iU^i,\mathrm{div}(U)\rangle=\mathrm{div}(Z)-|\mathrm{div}(U)|^2,\\
\langle U^i,\nabla_j\nabla_iU^j\rangle&=\nabla_j\langle U^i,\nabla_iU^j\rangle-\langle\nabla_jU^i,\nabla_iU^j\rangle=-\mathrm{div}(Z)-\langle\nabla_jU^i,\nabla_iU^j\rangle.
\end{align*}
Subtracting the second line from the first proves \eqref{eq-connection}.

To show that $\langle\nabla_iU_j,\nabla^jU^i\rangle\geq0$, we use that $UP$ is the differential of a map, which means that
\begin{equation}\label{eq-d2f}
\nabla_i\partial_jf=(\nabla_iU_k)P^k{}_j+U_k\nabla_iP^k{}_j
\end{equation}
is symmetric in $i$ and $j$. We consider separately the components of $\nabla_iU_j$ that are normal and tangential to the image of $df$. The last term of \eqref{eq-d2f} is tangential, so in the basis $e_a$ the normal component of $\nabla_aU_b$ is $s_b^{-1}H_{ab}$, where $H_{ab}=H_{ba}$ is the normal component of $\nabla_a\partial_bf$. In total, the normal components contribute
\begin{equation*}
\sum_{a,b}\frac{1}{s_as_b}|H_{ab}|^2\geq0.
\end{equation*}

For the tangential components we have to show that $\omega_{ijk}\omega^{jik}\geq0$, where $\omega_{ijk}=\langle\nabla_iU_j,U_k\rangle$ is skew-symmetric in $j$ and $k$ by \eqref{eq-U-isometry}. Taking the inner product of \eqref{eq-d2f} with $U_l$ and noting that $\nabla_iP_{lj}$ is symmetric in $j$ and $l$, we have
\begin{equation*}
\omega_{ikl}P^k{}_j-\omega_{ikj}P^k{}_l=\langle\nabla_i\partial_jf,U_l\rangle-\langle\nabla_i\partial_lf,U_j\rangle.
\end{equation*}
In the basis $e_a$ the left-hand side is $(s_b+s_c)\omega_{abc}$, and the sum of the right-hand side over the cyclic permutations of its three indices vanishes by the symmetry of $\nabla_i\partial_jf$. For any three distinct labels, say $1,2,3$, this says that the numbers $x=\omega_{123}$, $y=\omega_{231}$ and $z=\omega_{312}$ satisfy
\begin{equation*}
(s_2+s_3)x+(s_3+s_1)y+(s_1+s_2)z=0,
\end{equation*}
which we can write as
\begin{equation*}
x+y+z=\frac{s_1x+s_2y+s_3z}{s_1+s_2+s_3}.
\end{equation*}
The right-hand side is a weighted average of $x$, $y$ and $z$, so $(x+y+z)^2\leq x^2+y^2+z^2$. By the skew-symmetry of $\omega$, the six terms of $\sum_{a,b,c}\omega_{abc}\omega_{bac}$ in which $a,b,c$ is a permutation of $1,2,3$ add up to
\begin{equation*}
-2(xy+yz+zx)=x^2+y^2+z^2-(x+y+z)^2\geq0.
\end{equation*}

To complete the proof, we simply note that the terms with a repeated label are either zero or of the form $(\omega_{aac})^2$.
\end{proof}

\begin{rem}\label{rem-mass}
The vector field $Z$ can be thought of as a nonlinear analogue of the integrand of the ADM mass. To see this, we differentiate $\tau=\langle U^i,\partial_if\rangle$ and note that the derivative of $U$ does not contribute, as $\langle\nabla_jU_i,U_k\rangle$ is skew-symmetric in $i$ and $k$ and $P$ is symmetric. This gives
\begin{equation}\label{eq-dtau}
\nabla_j\tau=\langle U^i,\nabla_j\partial_if\rangle=\langle U^i,\nabla_i\partial_jf\rangle=\nabla^iP_{ij}-P_{jk}Z^k.
\end{equation}
That is, $P_{jk}Z^k=\nabla^iP_{ij}-\nabla_j\tr P$. If $f$ is the identity, $h$ is hyperbolic and $g=h+\eta$, then to first order in $\eta$ we have $P_{ij}=g_{ij}-\frac12\eta_{ij}$, and therefore
\begin{equation*}
-2Z_j=\nabla^i\eta_{ij}-\nabla_j\tr\eta,
\end{equation*}
which has the form of the integrand of the ADM mass, here over a hyperbolic background (see, for example, \cite{Michel2011}). In this sense \eqref{eq-connection} is a nonlinear version of the expansion of the scalar curvature as a divergence plus lower order terms. In fact, since $\K=2\sigma_2(P)=n(n-1)-(n-1)\tr\eta$ and $dV_g-dV_h=\frac12\tr\eta\,dV_h$ to first order, \eqref{eq-connection} becomes
\begin{equation*}
\left(\scal_g+n(n-1)\right)dV_g=-2\,\mathrm{div}(Z)\,dV_g+2(n-1)\left(dV_g-dV_h\right).
\end{equation*}
The two terms on the right-hand side are those that appear in the volume-renormalised mass of Dahl, Kr\"oncke and the author \cite{DahlKroenckeMcCormick2025}. On a closed manifold the divergence integrates to zero, and only the difference of the volumes is left.
\end{rem}
\subsection{Adding the harmonic map term}

To find the right equation, we first consider an arbitrary smooth function $\rho$ on $N^*$, in place of $\det P$ in Section~\ref{sec-strategy}. Using $\mathrm{div}(\rho U)=U_k\nabla^k\rho+\rho\,\mathrm{div}(U)$ and the product rule, we have
\begin{align*}
\langle U^j,\nabla_j\mathrm{div}(\rho U)\rangle&=\nabla_j\langle U^j,\mathrm{div}(\rho U)\rangle-\langle\mathrm{div}(U),\mathrm{div}(\rho U)\rangle\\
&=\Delta\rho+\rho\left(\mathrm{div}(Z)-|\mathrm{div}(U)|^2\right).
\end{align*}
Substituting for $\mathrm{div}(Z)$ from \eqref{eq-connection}, we obtain
\begin{equation}\label{eq-rho-term}
\Delta\rho=\langle U^j,\nabla_j\mathrm{div}(\rho U)\rangle+\frac\rho2\left(\scal_g+\K+|\mathrm{div}(U)|^2+\langle\nabla_iU_j,\nabla^jU^i\rangle\right).
\end{equation}

In particular, if $\mathrm{div}(\rho U)=0$ and $\rho\geq0$ then $2\Delta\rho\geq\rho\left(\scal_g+\K\right)$, which for $\rho=\det P$ is the pointwise argument in Section~\ref{sec-strategy}. If $f$ is an immersion and $\rho=\varphi^2$ is positive, then we can also integrate \eqref{eq-rho-term} over $N$. Integrating the first term on the right-hand side by parts and using $\rho\,\mathrm{div}(U)=\mathrm{div}(\rho U)-U_k\nabla^k\rho$ to complete the square, we obtain \eqref{eq-intro-square}.

However, the equation $\mathrm{div}(\rho U)=0$ only makes sense where $df$ is injective. We would like to choose $\rho$ to vanish where $df$ is close to losing rank and to add another term to the equation, so that it remains elliptic there. The obvious candidate is the harmonic map term $\mathrm{div}(df)$, but for this to be useful we need a function whose Laplacian contains $\langle U^j,\nabla_j\mathrm{div}(df)\rangle$, in the same way as $\Delta\rho$ contains the first term on the right-hand side of \eqref{eq-rho-term}.

It turns out that this function is $\tau=\tr P$. To see this, we prove a Bochner formula for $\tau$ in the spirit of that of Eells and Sampson \cite{EellsSampson1964}, with $\tau$ in place of the energy density $\frac12|df|^2$ and $\langle\nabla_jU^i,\nabla^j\partial_if\rangle$ in place of $|\nabla df|^2$. Taking the divergence of \eqref{eq-dtau} gives
\begin{equation}\label{eq-lap-tau}
\Delta\tau=\langle U^i,\nabla^j\nabla_j\partial_if\rangle+\langle\nabla_jU^i,\nabla^j\partial_if\rangle.
\end{equation}
Using $\nabla_j\partial_if=\nabla_i\partial_jf$ and commuting derivatives, we obtain
\begin{equation}\label{eq-commute}
\nabla^j\nabla_j\partial_if=\nabla_i\,\mathrm{div}(df)+R^h(\partial^jf,\partial_if)\partial_jf+(\Ric_g)_i{}^k\partial_kf.
\end{equation}
The inner product of the last term with $U^i$ is $\langle\Ric_g,P\rangle$, and that of the curvature term, evaluated in the bases $e_a$ and $v_a$ as before, is
\begin{equation}\label{eq-KL}
\Lc=-\sum_{a\neq b}s_a^2s_bK_h(v_a,v_b).
\end{equation}
The last term of \eqref{eq-lap-tau} also has a sign, since by \eqref{eq-d2f} we have
\begin{equation}\label{eq-F}
\langle\nabla_jU^i,\nabla^j\partial_if\rangle=P^{ik}\langle\nabla_jU_i,\nabla^jU_k\rangle\geq0,
\end{equation}
where the term containing $\nabla P$ vanishes because $\langle\nabla_jU_i,U_k\rangle$ is skew-symmetric in $i$ and $k$.

Adding $\Delta\tau$ and $\Delta\rho$, we have established that for any map $f$ and any function $\rho$, on $N^*$,
\begin{align}
\Delta(\tau+\rho)={}&\langle U^j,\nabla_j\mathrm{div}(df+\rho U)\rangle+\langle\Ric_g,P\rangle+\Lc+P^{ik}\langle\nabla_jU_i,\nabla^jU_k\rangle\nonumber\\
&+\frac\rho2\left(\scal_g+\K+|\mathrm{div}(U)|^2+\langle\nabla_iU_j,\nabla^jU^i\rangle\right).\label{eq-general}
\end{align}

The first term on the right-hand side is the only one that contains third derivatives of $f$, and it vanishes if $\mathrm{div}(df+\rho U)=0$. For the terms that contain the curvature of $h$, note that if $K_h\leq0$ then
\begin{equation*}
\K\geq0\qquad\text{and}\qquad\Lc\geq0.
\end{equation*}

\subsection{Choosing the weight}

We now choose $\rho$ as a function of $\det P$. At a maximum of $\tau+\rho$ the left-hand side of \eqref{eq-general} is nonpositive, and we would like to use the term $\frac\rho2\left(\scal_g+\K\right)$ to bound $\det P$ there, as in the conformal case. For this we need to compare $\K$ with $\det P$.

\begin{lem}\label{lem-amgm}
Suppose that $K_h\leq-1$, or that $m=n$ and $h$ satisfies \eqref{eq-einstein-target}. Then
\begin{equation}\label{eq-amgm}
\K\geq n(n-1)(\det P)^{2/n}.
\end{equation}
\end{lem}

\begin{proof}
If $K_h\leq-1$ then $\K\geq2\sigma_2(P)$. The $n(n-1)/2$ terms of $\sigma_2(P)$ have geometric mean $(\det P)^{2/n}$, and \eqref{eq-amgm} follows from the arithmetic--geometric mean inequality.

If instead $h$ satisfies \eqref{eq-einstein-target}, then we use the same inequality with weights. For $a\neq b$ we put
\begin{equation*}
w_{ab}=-\frac{K_h(v_a,v_b)}{n(n-1)}\geq0.
\end{equation*}
Since $m=n$, the vectors $v_1,\ldots,v_n$ are an orthonormal basis of the tangent space of $M$. For fixed $a$, the sum of $K_h(v_a,v_b)$ over $b\neq a$ is therefore $\Ric_h(v_a,v_a)=-(n-1)$, and the sum of $w_{ab}$ over $b\neq a$ is $\frac1n$. In particular, the sum of all of the weights is one, and we obtain
\begin{equation*}
\frac{\K}{n(n-1)}=\sum_{a\neq b}w_{ab}\,s_as_b\geq\prod_{a\neq b}(s_as_b)^{w_{ab}}=\prod_as_a^{2/n}=(\det P)^{2/n},
\end{equation*}
since each $s_a$ appears in the product with the exponent $\sum_{b\neq a}(w_{ab}+w_{ba})=\frac2n$.
\end{proof}

Note that the Einstein condition ensures that all of these exponents are equal. From now on we assume that $\scal_g\geq-n(n-1)$ and that $h$ satisfies one of the two conditions in Lemma~\ref{lem-amgm}.

If we take $\rho=t\,b(\det P)$, where $t>0$ is a constant and $b$ is a nonnegative function, then \eqref{eq-amgm} implies
\begin{equation*}
\frac\rho2\left(\scal_g+\K\right)\geq\frac{n(n-1)}2\,t\,b(\det P)\left((\det P)^{2/n}-1\right).
\end{equation*}

We would like this to be at least a multiple of $t\left(\det P-1\right)$, since a bound for the latter that does not depend on $t$ implies that $\det P$ is at most one in the limit $t\to\infty$. To this end, we impose
\begin{equation}\label{eq-b-condition}
b(y)\left(y^{2/n}-1\right)\geq\frac2n(y-1)\qquad\text{for all }y\geq0.
\end{equation}
In this case we have
\begin{equation}\label{eq-weight}
\frac\rho2\left(\scal_g+\K\right)\geq(n-1)\,t\left(\det P-1\right).
\end{equation}

For $b(y)=y$, \eqref{eq-b-condition} follows from the convexity of $y^{1+2/n}$, but we also want $b$ to vanish near zero. Note that the left-hand side of \eqref{eq-b-condition} only increases if we decrease $b(y)$ for $y<1$ and increase it for $y>1$. Any convex function $b\geq0$ with $b(0)=0$ and $b(1)=1$ will then do, since it lies below $y$ on $[0,1]$ and above it on $[1,\infty)$. Specifically, we fix a smooth nondecreasing function $\chi:\R\to[0,1]$ with $\chi=0$ on $(-\infty,\frac14]$ and $\chi=1$ on $[\frac12,\infty)$, and put
\begin{equation*}
b(y)=\frac{\int_0^y\chi(s)\,ds}{\int_0^1\chi(s)\,ds}.
\end{equation*}
This function is smooth, convex and nondecreasing, and satisfies
\begin{equation}\label{eq-b-props}
b=0\ \text{ on }(-\infty,1/4],\qquad b(1)=1,\qquad0\leq b'\leq2,\qquad0\leq b(y)\leq2y\ \text{ for }y\geq0.
\end{equation}
The function $b$ is fixed from now on, and constants may depend on it.

Since $b$ vanishes near zero, $b(\det P)U$ vanishes near the set where $df$ is not injective and can be extended by zero to all of $N$. More precisely, for a real $m\times n$ matrix $Q$ we let $P$ be the symmetric nonnegative matrix with $P^2=Q^tQ$ and put $U=QP^{-1}$ if $\det P>0$. For $t\geq0$ we define
\begin{equation}\label{eq-flux}
\A_t(Q)=Q+t\,b(\det P)U,
\end{equation}
where the last term is zero if $\det P=0$. Note that $\A_t(Q)$ is a smooth function of $Q$, because $\A_t(Q)=Q$ where $\det P<\frac14$.

For a map $f$ we define $\A_t(df)$ in the same way. From now on we always write
\begin{equation*}
\rho=t\,b(\det P),
\end{equation*}
so that $\A_t(df)=df+\rho U$. Note that $\mathrm{div}(\A_t(df))=0$ is the harmonic map equation near every point where $\det P=0$.

\subsection{The Ricci curvature term}

If we imposed $\mathrm{div}(\A_t(df))=0$, then $\langle\Ric_g,P\rangle$ would be the only term on the right-hand side of \eqref{eq-general} that we cannot control. Specifically, if $C_0\geq0$ is a constant with $\Ric_g\geq-C_0\,g$, then this term is at least $-C_0\tau$, and $\tau$ could be large at a maximum of $\tau+\rho$.

For a real-valued function $u$ there is a simple way to handle such a term. Namely, if $\Delta u=\kappa(u-u_1)$ for a fixed function $u_1$ and a constant $\kappa$, then the Bochner formula implies
\begin{equation}\label{eq-model-ricci}
\Delta|\nabla u|\geq(\kappa-C_0)|\nabla u|-\kappa|\nabla u_1|
\end{equation}
where $\nabla u\neq0$, and for $\kappa>C_0$ the right-hand side is positive where $|\nabla u|$ is large.

To add a term of this kind to the equation for $f$ we need a substitute for the difference $u_1-u$, and for this we use that $M$ has nonpositive curvature. Let $f_1:N\to M$ be a fixed smooth map homotopic to $F$. If $f$ is another map homotopic to $F$, then we can lift a homotopy from $f$ to $f_1$ to the universal covers of $N$ and $M$. By the Cartan--Hadamard theorem, any two points of the universal cover of $M$ are joined by a unique geodesic, which depends smoothly on the two points. Since the deck transformations are isometries, they map the geodesics between the lifts of $f(x)$ and $f_1(x)$ to each other, and we obtain a homotopy $f_\theta$, $\theta\in[0,1]$, from $f_0=f$ to $f_1$ such that $\theta\mapsto f_\theta(x)$ is a geodesic in $M$ for every $x\in N$. We call this the \emph{geodesic homotopy} from $f$ to $f_1$, and we put
\begin{equation*}
V_f=\frac{\partial f_\theta}{\partial\theta}\Big|_{\theta=0}.
\end{equation*}
This is a vector field along $f$, that is, $V_f(x)$ is tangent to $M$ at $f(x)$. It is as smooth as $f$ is, its length is the distance between the lifts of $f(x)$ and $f_1(x)$, and if $M=\R^m$ then it is simply $f_1-f$. In some cases, for example if $F$ is constant and $M$ is not simply connected, the geodesic homotopy also depends on the homotopy that we lift. When we speak of a map $f$ homotopic to $F$, we therefore always consider $f$ together with a geodesic homotopy from $f$ to $f_1$.

We now define the polar equation to be
\begin{equation}\label{eq-polar}
\mathrm{div}\left(\A_t(df)\right)+\kappa V_f=0,\qquad\kappa=C_0+n-1.
\end{equation}
For $t=0$ and $M=\R^m$ this is the equation $\Delta f=\kappa(f-f_1)$, as above. The reason for this value of $\kappa$ is that $(\kappa-C_0)\tau$ then has the same factor $n-1$ as the right-hand side of \eqref{eq-weight}.

To see that the new term contributes to \eqref{eq-general} in the same way as in \eqref{eq-model-ricci}, we need the following lemma.

\begin{lem}\label{lem-V}
Let $f$ be a smooth map homotopic to $F$. If $s_a>0$ at a point of $N$, then at this point
\begin{equation}\label{eq-V-bound}
\langle\nabla_{e_a}V_f,v_a\rangle\leq|df_1(e_a)|-s_a.
\end{equation}
\end{lem}

\begin{proof}
For a tangent vector $v$ to $N$, $\theta\mapsto df_\theta(v)$ is a Jacobi field, and we use the well-known fact that in a manifold of nonpositive curvature the length $|J|$ of a Jacobi field $J$ along a geodesic $c$ is a convex function. Indeed, the Jacobi equation gives
\begin{equation}\label{eq-jacobi}
\frac12\left(|J|^2\right)''=|J'|^2-\langle R^h(J,c')c',J\rangle\geq|J'|^2,
\end{equation}
from which one can quickly check that $\left(|J|^2+\varepsilon^2\right)^{1/2}$ is convex for every $\varepsilon>0$. Letting $\varepsilon\to0$, we see that the same is true for $|J|$.

For $v=e_a$ we have $df(e_a)=s_av_a$, and the covariant derivative of $df_\theta(e_a)$ in the direction of $\theta$ at $\theta=0$ is $\nabla_{e_a}V_f$. By convexity we then have
\begin{equation*}
\langle\nabla_{e_a}V_f,v_a\rangle=\frac{d}{d\theta}\Big|_{\theta=0}|df_\theta(e_a)|\leq|df_1(e_a)|-|df(e_a)|=|df_1(e_a)|-s_a.\qedhere
\end{equation*}
\end{proof}

The same argument is used in the proof of Hartman's uniqueness theorem for harmonic maps \cite{Hartman1967}. Summing \eqref{eq-V-bound} over $a$, we see that for a solution of the polar equation the first term on the right-hand side of \eqref{eq-general} satisfies
\begin{equation}\label{eq-V-term}
-\kappa\langle U^j,\nabla_jV_f\rangle\geq\kappa\left(\tau-\sum_a|df_1(e_a)|\right)\geq\kappa\left(\tau-\sqrt n\,|df_1|\right)
\end{equation}
on $N^*$, exactly as for real-valued functions.

\begin{rem}\label{rem-gauge}
Where $df$ is injective, the tangential part of the polar equation can be read as a gauge condition. By \eqref{eq-pullback} and the Gauss formula for $f$, as an isometric immersion of $(N^*,\bar g)$ in $(M,h)$, we have
\begin{equation*}
\nabla_i\partial_jf=\left(\overline\Gamma^k_{ij}-\Gamma^k_{ij}\right)\partial_kf+\mathrm{II}_{ij},
\end{equation*}
where $\overline\Gamma$ are the Christoffel symbols of $\bar g$ and $\mathrm{II}$ is the second fundamental form of $f$. In particular, the tangential part of the harmonic map equation is $W^k=0$, where $W^k=g^{ij}\left(\overline\Gamma^k_{ij}-\Gamma^k_{ij}\right)$. This is the harmonic gauge condition of DeTurck's trick \cite{DeTurck1983}, with $\bar g$ as the background metric. For the polar equation, we take the inner product of \eqref{eq-polar} with $U_i$, and the corresponding condition is $P_{ik}W^k+\nabla_i\rho+\rho Z_i+\kappa\langle V_f,U_i\rangle=0$.
\end{rem}
\section{The volume comparison}\label{sec-volume}

In this section we prove \eqref{eq-main}, assuming that the polar equation has a solution homotopic to $F$ for every $t$. We first prove a lower bound for $\Delta(\tau+\rho)$ on all of $N$, and then apply the maximum principle.

\subsection{A Bochner formula}

For a solution of the polar equation, \eqref{eq-general} and \eqref{eq-V-term} provide a lower bound for $\Delta(\tau+\rho)$, but only where $df$ is injective. Near the points where $df$ is not injective we have $\rho=0$, and the only difficulty is that $\tau$, the sum of the singular values of $df$, need not be differentiable where a singular value vanishes. This is the same difficulty that one has with $|\nabla u|$ for a real-valued function $u$, and as in that case we handle it by a regularisation.

\begin{prop}\label{prop-bochner}
Let $t\geq0$ and let $f:(N,g)\to(M,h)$ be a smooth solution of \eqref{eq-polar} homotopic to $F$. Then $\tau+\rho$ is Lipschitz, and in the sense of distributions
\begin{align}
\Delta(\tau+\rho)\geq{}&\kappa\left(\tau-\sqrt n\,|df_1|\right)+\langle\Ric_g,P\rangle+\Lc\nonumber\\
&+\frac\rho2\left(\scal_g+\K\right)+\frac{|\nabla_iP_{kj}-\nabla_jP_{ki}|^2}{4(1+\tau)}.\label{eq-bochner}
\end{align}
\end{prop}

Here $\K$ and $\Lc$ are defined by \eqref{eq-K} and \eqref{eq-KL} at every point of $N$, with no contribution from the terms in which a singular value vanishes.

We will not need the last term of \eqref{eq-bochner} to compare volumes, but it is the key to the Liouville theorem in Section~\ref{sec-liouville}. There we apply the proposition to maps from $\R^n$ to $\R^m$ that satisfy $\mathrm{div}\left(\A_t(Df)\right)=0$, which is possible because the following proof is local (in this case $\kappa=0$, and $\tau+\rho$ is only locally Lipschitz).

\begin{proof}
On the set $N^*$ where $df$ is injective we use \eqref{eq-general} and \eqref{eq-V-term}, and by Lemma~\ref{lem-identity} we then only have to show that the term \eqref{eq-F} is at least the last term of \eqref{eq-bochner}. Interchanging $i$ and $j$ in \eqref{eq-d2f} and subtracting, we have
\begin{equation*}
U_k\left(\nabla_iP^k{}_j-\nabla_jP^k{}_i\right)=(\nabla_jU_k)P^k{}_i-(\nabla_iU_k)P^k{}_j,
\end{equation*}
where by \eqref{eq-U-isometry} the left-hand side has the same norm as $\nabla_iP_{kj}-\nabla_jP_{ki}$. The eigenvalues of $P$ are at most $\tau$, so $P^2\leq\tau P$ and we obtain
\begin{equation}\label{eq-curl-F}
|\nabla_iP_{kj}-\nabla_jP_{ki}|^2\leq4(P^2)^{jk}\langle\nabla_iU_j,\nabla^iU_k\rangle\leq4\tau P^{jk}\langle\nabla_iU_j,\nabla^iU_k\rangle.
\end{equation}
This proves \eqref{eq-bochner} on $N^*$.

By a partition of unity, it now remains to prove \eqref{eq-bochner} on the open set $N_0=\{\det P<\frac14\}$, where $\rho=0$, since this set and $N^*$ cover $N$. For a parameter $\delta\in(0,1]$ we define $P_\delta$ by \eqref{eq-B} with $\bar g+\delta^2g$ in place of $\bar g$ and put $\tau_\delta=\tr P_\delta$. That is, $P_\delta$ has the same eigenvectors as $P$, with eigenvalues $(s_a^2+\delta^2)^{1/2}$, and in contrast to $P$ it is smooth on all of $N_0$.

To compute $\Delta\tau_\delta$ we consider the graph of $f$, that is, the map $x\mapsto(f(x),x)$ from $N_0$ to $M\times N$ with the metric $h+\delta^2g$. This is an immersion, and as the pull-back of $h+\delta^2g$ is $\bar g+\delta^2g$, the symmetric factor in the polar decomposition of its differential is $P_\delta$. We can therefore apply \eqref{eq-lap-tau}, \eqref{eq-F} and \eqref{eq-curl-F} to this map on all of $N_0$. Its second component is the identity map of $N$, whose second derivatives vanish, and we obtain
\begin{equation*}
\Delta\tau_\delta\geq(P_\delta^{-1})^{ik}\langle\partial_kf,\nabla^j\nabla_j\partial_if\rangle+\frac{|\nabla_i(P_\delta)_{kj}-\nabla_j(P_\delta)_{ki}|^2}{4\tau_\delta}.
\end{equation*}
By \eqref{eq-commute} and $\mathrm{div}(df)=-\kappa V_f$, the first term on the right-hand side is equal to
\begin{equation*}
-\kappa\sum_a\frac{s_a}{(s_a^2+\delta^2)^{1/2}}\langle\nabla_{e_a}V_f,v_a\rangle+\langle\Ric_g,P^2P_\delta^{-1}\rangle-\sum_{a\neq b}\frac{s_a^2s_b^2}{(s_b^2+\delta^2)^{1/2}}K_h(v_a,v_b).
\end{equation*}
Since $0\leq s_b-s_b^2(s_b^2+\delta^2)^{-1/2}\leq\delta$, the last two of these terms differ from $\langle\Ric_g,P\rangle+\Lc$ by at most $C\delta$, where $C$ depends on $f$ but not on $\delta$, and by \eqref{eq-V-bound} the first is at least $\kappa\left(\tau-\sqrt n\,|df_1|\right)-C\delta$. On $N_0$ we therefore have
\begin{equation}\label{eq-boch-delta}
\Delta\tau_\delta\geq\kappa\left(\tau-\sqrt n\,|df_1|\right)+\langle\Ric_g,P\rangle+\Lc-C\delta+\frac{|\nabla_i(P_\delta)_{kj}-\nabla_j(P_\delta)_{ki}|^2}{4(1+\tau_\delta)}.
\end{equation}

As $\delta\to0$ we clearly have $P_\delta\to P$ uniformly, but we also need the convergence of the first derivatives. Differentiating $P_\delta^2=(df)^*df+\delta^2\Id$, we have at each point, in the basis $e_a$,
\begin{equation*}
\left((s_a^2+\delta^2)^{1/2}+(s_b^2+\delta^2)^{1/2}\right)\nabla_c(P_\delta)_{ab}=\langle\nabla_c\partial_af,\partial_bf\rangle+\langle\partial_af,\nabla_c\partial_bf\rangle.
\end{equation*}
The right-hand side does not depend on $\delta$, and its absolute value is at most $(s_a+s_b)|\nabla df|$. It follows that $|\nabla_c(P_\delta)_{ab}|\leq|\nabla df|$ and that $\nabla_c(P_\delta)_{ab}$ converges at every point as $\delta\to0$. In particular, $P$ is Lipschitz and $\nabla P_\delta\to\nabla P$ in $L^2$ on compact subsets of $N_0$ by dominated convergence.

Multiplying \eqref{eq-boch-delta} by a nonnegative test function supported in $N_0$, integrating by parts on the left-hand side and letting $\delta\to0$, we obtain \eqref{eq-bochner} on $N_0$.
\end{proof}

\subsection{The maximum principle}

We now apply the maximum principle to $\tau+\rho$, and this is the only place in the proof of \eqref{eq-main} where the scalar curvature bound is used.

\begin{prop}\label{prop-volume}
There is a constant $C$, depending only on $g$, $h$ and $f_1$, such that for every $t\geq0$ every smooth solution $f$ of \eqref{eq-polar} homotopic to $F$ satisfies
\begin{equation}\label{eq-sup-tau-rho}
\tau+\rho\leq t+C\qquad\text{on }N.
\end{equation}
In particular, $|df|\leq t+C$, and for $t>0$ the volume stretch of $f$ satisfies
\begin{equation}\label{eq-key}
\det P\leq1+\frac Ct\qquad\text{on }N.
\end{equation}
\end{prop}

\begin{proof}
Discarding the nonnegative terms $\Lc$ and $|\nabla_iP_{kj}-\nabla_jP_{ki}|^2$ in \eqref{eq-bochner} and using $\Ric_g\geq-C_0\,g$, $\kappa=C_0+n-1$ and \eqref{eq-weight}, we have
\begin{equation}\label{eq-max-principle}
\Delta(\tau+\rho)\geq(n-1)\left(\tau+t(\det P-1)-D\right),\qquad D=\frac{\kappa\sqrt n}{n-1}\max_N|df_1|.
\end{equation}
At a maximum of $\tau+\rho$ this bounds $\tau+t(\det P-1)$ from above. To obtain a bound for $\tau+\rho$ itself, recall that $b(y)\leq y$ for $y\leq1$, while for $y\geq1$ we have $b(y)-1\leq2(y-1)$ by \eqref{eq-b-props}. In both cases it follows that
\begin{equation*}
\tau+\rho-t=\tau+t\left(b(\det P)-1\right)\leq2\max\{\tau+t(\det P-1),0\}.
\end{equation*}

We now show that $\tau+\rho\leq t+2D$ on $N$. If this is not the case, then the positive part $w$ of $\tau+\rho-t-2D$ is a Lipschitz function that does not vanish identically, and by the inequality above the right-hand side of \eqref{eq-max-principle} is positive where $w>0$. Multiplying \eqref{eq-max-principle} by $w$ and integrating by parts, we obtain
\begin{equation*}
-\int_N|\nabla w|^2\,dV_g\geq(n-1)\int_N\left(\tau+t(\det P-1)-D\right)w\,dV_g>0,
\end{equation*}
which is a contradiction.

This proves \eqref{eq-sup-tau-rho} with $C=2D$, and the bound on $|df|$ follows from $|df|\leq\tau$. Finally, \eqref{eq-key} is clear where $\det P\leq1$, and where $\det P>1$ we have $b(\det P)\geq\det P$ and therefore $t\det P\leq\rho\leq t+C$.
\end{proof}

\subsection{Existence of solutions implies the volume comparison}

Solutions of the polar equation are provided by the following theorem, which we prove in Sections~\ref{sec-centre}--\ref{sec-hessian}.

\begin{thm}\label{thm-existence}
The map $f_1$ can be chosen such that for every $t>0$ there is a smooth solution $f:(N,g)\to(M,h)$ of the polar equation \eqref{eq-polar} that is homotopic to $F$.
\end{thm}

\begin{proof}[Proof of the inequality in Theorems~\ref{thm-main} and~\ref{thm-einstein}, assuming Theorem~\ref{thm-existence}]
For every $t>0$ let $f_t$ be a solution as in Theorem~\ref{thm-existence}. By \eqref{eq-key} we have
\begin{equation*}
\Vmin(F)\leq\Vc(f_t)=\int_N\det P\,dV_g\leq\left(1+\frac Ct\right)\Vol_g(N),
\end{equation*}
where $C$ does not depend on $t$, and we let $t\to\infty$.
\end{proof}

Note that it does not matter whether the maps $f_t$ themselves converge, since we only use their volumes. In fact, for the volume comparison we do not need the pointwise bound \eqref{eq-key} either, since integrating \eqref{eq-max-principle} over $N$ directly gives
\begin{equation*}
\int_N\det P\,dV_g\leq\left(1+\frac Dt\right)\Vol_g(N),
\end{equation*}
which corresponds to the integral argument in Section~\ref{sec-strategy}. The maximum principle is only needed for the bound on $|df|$, which we use in the proof of existence.
\section{Ellipticity of the polar equation}\label{sec-centre}

In this section we show that the polar equation is elliptic. We work at a single point and in orthonormal bases, so that $\A_t$ is a function of real $m\times n$ matrices, and we write $X:Y=\tr(X^tY)$ for the inner product of two such matrices and $|X|^2=X:X$.

The principal symbol of the linearisation of the polar equation at a map with $df=A$ is
\begin{equation*}
v\longmapsto D\A_t(A)[v\xi^t]\,\xi,\qquad v\in\R^m,\ \xi\in\R^n,
\end{equation*}
which for the harmonic map equation is simply $|\xi|^2v$, and we have to show that it is invertible for $\xi\neq0$. For a system one usually does this by proving that
\begin{equation*}
D\A_t(A)[v\xi^t]:(v\xi^t)\geq c|v|^2|\xi|^2
\end{equation*}
for some $c>0$, which is known as the Legendre--Hadamard condition.

Somewhat surprisingly, the polar equation does not satisfy this condition, and we give an example at the end of the section.

However, we are free to multiply the equation by an invertible matrix, much as one uses a weight to make an operator such as $\Delta+\langle\nabla w,\nabla\cdot\rangle$ self-adjoint. We will show that for every $A$ there is a positive definite matrix $W_A$ such that $W_AD\A_t(A)$ satisfies the Legendre--Hadamard condition.

To see how to choose $W_A$, suppose for the moment that $m=n$ and that $A$ is symmetric and positive definite. Then $U=I$ at $A$ and
\begin{equation*}
\A_t(A)=A+t\,b(\det A)I.
\end{equation*}
After multiplication by $A^{-1}$, the second term becomes a multiple of $\det(A)A^{-1}$, which is the derivative of the determinant at $A$. This suggests that we compare $A^{-1}\left(\A_t(Q)-\A_t(A)\right):(Q-A)$ with the remainder in the first order Taylor expansion of the determinant,
\begin{equation*}
\det Q-\det A-\det(A)A^{-1}:(Q-A).
\end{equation*}

This remainder vanishes if $Q-A$ has rank one, which is all that we need for ellipticity.

The determinant is also useful because its integral only depends on the homotopy class of a map, in the sense that for maps between closed oriented manifolds of dimension $n$ the integral of $\det(df)$ is the degree times the volume of the target. Similarly, for a map $f:\R^n\to\R^n$ the integral of $\det(Df)$ over a ball is determined by the values of $f$ on the boundary. That is, the remainder with $Q=Df$ is a divergence, and we will integrate it by parts in Section~\ref{sec-liouville}.

We now make this precise for any $m\geq n$ and any $A$, including those of rank less than $n$. We write $A=EP_A$, where $P_A$ is the symmetric nonnegative matrix with $P_A^2=A^tA$ and $E$ is an $m\times n$ matrix with $E^tE=I$. If $P_A$ is invertible then $E$ is the factor $U$ of $A$, and otherwise we choose one such $E$. The derivative of the determinant at an $n\times n$ matrix $X$ is the matrix of cofactors of $X$, which we denote by $\cof X$. In particular, $\cof P_A=\det(P_A)P_A^{-1}$ if $P_A$ is invertible, and the remainder is then
\begin{equation}\label{eq-remainder}
R_A(Q)=\det(E^tQ)-\det P_A-E\cof P_A:(Q-A).
\end{equation}

We want $W_A$ to agree with $P_A^{-1}$ on the image of $E$, and at the same time to satisfy a bound that depends only on an upper bound for $|A|$. To this end, we replace the small eigenvalues of $P_A$, which is possible because $b$ vanishes near zero. Specifically, for $|A|\leq K$ with $K\geq1$ we let $\widehat P_A$ be the matrix with the same eigenvectors as $P_A$ in which each eigenvalue $s$ is replaced by $\max\{s,\mu\}$, where $\mu=\frac14K^{1-n}$, and put
\begin{equation}\label{eq-WA}
W_A=E\widehat P_A^{-1}E^t+\mu^{-1}(I-EE^t).
\end{equation}
If $\widehat P_A\neq P_A$, then $\det P_A\leq\det\widehat P_A\leq\mu K^{n-1}=\frac14$, and $b$ vanishes at both of these determinants. With $p_A=\det\widehat P_A$ and $\beta_A=t\,b(p_A)/p_A$ we have, in all cases,
\begin{equation}\label{eq-pA}
t\,b(\det P_A)W_AE=\beta_AE\cof P_A,\qquad t\,b(p_A)=\beta_A\det P_A.
\end{equation}

\begin{lem}\label{lem-centre}
For $t\geq0$ and $|A|\leq K$, the matrix $W_A$ is symmetric with $K^{-1}I\leq W_A\leq\mu^{-1}I$, and for every $m\times n$ matrix $Q$ we have
\begin{equation}\label{eq-coercive}
W_A\left(\A_t(Q)-\A_t(A)\right):(Q-A)\geq K^{-1}|Q-A|^2+\beta_AR_A(Q).
\end{equation}
In particular, for $v\in\R^m$ and $\xi\in\R^n$,
\begin{equation}\label{eq-LH}
W_AD\A_t(A)[v\xi^t]:(v\xi^t)\geq K^{-1}|v|^2|\xi|^2.
\end{equation}
\end{lem}

\begin{proof}
The bounds on $W_A$ follow from $\mu I\leq\widehat P_A\leq KI$, and they imply that the first terms of $\A_t(Q)=Q+t\,b(\det P)U$ and $\A_t(A)$ contribute $W_A(Q-A):(Q-A)\geq K^{-1}|Q-A|^2$ to the left-hand side of \eqref{eq-coercive}. By \eqref{eq-pA}, the term $t\,b(\det P_A)W_AE$ in $W_A\A_t(A)$ cancels with the last term of \eqref{eq-remainder}, so it suffices to show that
\begin{equation}\label{eq-coercive-reduced}
t\,b(\det P)W_AU:(Q-A)\geq\beta_A\left(\det(E^tQ)-\det P_A\right).
\end{equation}
This is clear if $\det P=0$, as the left-hand side and $\det(E^tQ)$ then both vanish, and from now on we assume that $\det P>0$.

The key to the argument is that this follows from the convexity of $b$, as \eqref{eq-b-condition} does. We first show that for $x=\det P/p_A$ we have
\begin{equation}\label{eq-two-traces}
W_AU:Q\geq nx^{1/n}\qquad\text{and}\qquad W_AU:A\leq n.
\end{equation}
For the first inequality, note that $W_AU:Q=\tr\left((U^tW_AU)P\right)$ is the trace of a product of two positive definite matrices. By the arithmetic--geometric mean inequality for the eigenvalues of this product, the trace is at least $n\left(\det(U^tW_AU)\det P\right)^{1/n}$. Here $\det(U^tW_AU)\geq p_A^{-1}$ by the min--max principle, since $U^tU=I$ and the $n$ smallest eigenvalues of $W_A$ are the reciprocals of the eigenvalues of $\widehat P_A$. The second inequality holds because the singular values of $W_AA=E\widehat P_A^{-1}P_A$ are at most one, and therefore so are the absolute values of the diagonal entries of $U^tW_AA$.

By the convexity of $b$ and $b(0)=0$, we have $b(\det P)\geq x\,b(p_A)$ if $x\geq1$ and the opposite inequality if $x\leq1$. In both cases we obtain
\begin{equation*}
b(\det P)\left(x^{1/n}-1\right)\geq b(p_A)\,x\left(x^{1/n}-1\right)\geq\frac1n\,b(p_A)(x-1),
\end{equation*}
where the second inequality follows from the convexity of $x^{1+1/n}$. Together with \eqref{eq-two-traces} this gives
\begin{equation*}
t\,b(\det P)W_AU:(Q-A)\geq n\,t\,b(\det P)\left(x^{1/n}-1\right)\geq t\,b(p_A)(x-1)=\beta_A\left(\det P-\det P_A\right),
\end{equation*}
where the last equality follows from \eqref{eq-pA} and the definition of $\beta_A$. Finally, $\det(E^tQ)=\det(E^tU)\det P\leq\det P$, as the singular values of $E^tU$ are at most one. This proves \eqref{eq-coercive-reduced}, and with it \eqref{eq-coercive}.

To obtain \eqref{eq-LH}, we take $Q=A+\varepsilon v\xi^t$ in \eqref{eq-coercive}, divide by $\varepsilon^2$ and let $\varepsilon\to0$. Note that $R_A(Q)=0$ for this $Q$, since the determinant of $E^tQ$ is an affine function of $\varepsilon$.
\end{proof}

The following example shows that the matrix $W_A$ is needed.

\begin{rem}\label{rem-nonmonotone}
Let $m=n$ and $A=\diag(a,a^{-1},1,\ldots,1)$ with $a>1$, and let $\xi=e_1+e_2$, $v=2e_1-e_2$ and $H=v\xi^t$. At $A$ we have $P=A$, $U=I$ and $\det P=1$. Differentiating $Q=UP$, one can check that in the direction $H$ the derivative of $\det P$ is $\tr(A^{-1}H)=2/a-a$, and that the derivative of $U$ has inner product $9/(a+a^{-1})$ with $H$. We therefore have
\begin{equation*}
D\A_t(A)[H]:H=10+t\left(\frac9{a+a^{-1}}+b'(1)\left(\frac2a-a\right)\right),
\end{equation*}
and since $b'(1)\geq1$, for every $t>0$ this is negative when $a$ is sufficiently large. Furthermore, for $H'=e_1\xi^t$ one can check in the same way that
\begin{equation*}
D\A_t(A)[H]:H'-D\A_t(A)[H']:H=t\,b'(1)\left(a^{-1}-a\right).
\end{equation*}
That is, the principal symbol is not symmetric, and therefore the polar equation is not the Euler--Lagrange equation of a functional of $df$.
\end{rem}
\section{Existence of solutions}\label{sec-existence}

In this section we prove Theorem~\ref{thm-existence}, up to a Liouville theorem that is the subject of the next two sections. To find a solution with $t=t_0$ for a fixed $t_0>0$, we choose $f_1$ such that we know a solution with $t=0$, and let $t$ increase.

The argument is simplest when the linearisation of the polar equation with respect to the pair $(t,f)$ is surjective at every solution. In this case, by the implicit function theorem, these pairs, where $t\in[0,t_0]$ and $f$ is a solution homotopic to $F$, form a one-dimensional manifold, whose boundary points are the solutions with $t=0$ and with $t=t_0$ (the same argument shows, for example, that the solutions of the vacuum constraint equations form a manifold \cite{Bartnik2005}). If this manifold is compact, then it is a finite union of circles and closed intervals and has an even number of boundary points. In particular, if there is exactly one solution with $t=0$, then there must be a solution with $t=t_0$. This is the idea of the degree modulo two for Fredholm maps \cite{Smale1965}.

We first show that there is exactly one solution with $t=0$, and then carry out the argument above after perturbing the equation so that the linearisation is surjective. For the set of solutions to be compact, we need bounds on their derivatives of every order, which we prove at the end of the section.

\subsection{The solution with $t=0$}

Until now, $f_1$ was an arbitrary smooth map homotopic to $F$. We take any smooth map $f_*$ homotopic to $F$ and put
\begin{equation*}
f_1(x)=\exp_{f_*(x)}\left(-\frac1\kappa\,\mathrm{div}(df_*)(x)\right).
\end{equation*}
The maps $x\mapsto\exp_{f_*(x)}\left(-\frac\theta\kappa\,\mathrm{div}(df_*)(x)\right)$, $\theta\in[0,1]$, are then the geodesic homotopy from $f_*$ to $f_1$. In particular, $V_{f_*}=-\frac1\kappa\,\mathrm{div}(df_*)$, and therefore $f_*$ solves the polar equation with $t=0$.

For a map $f:N\to M$ and a fixed $\alpha\in(0,1)$, we write $C^{l,\alpha}(f^*TM)$ for the space of vector fields along $f$ of class $C^{l,\alpha}$.

\begin{lem}\label{lem-start}
The map $f_*$ is the only solution of \eqref{eq-polar} with $t=0$ that is homotopic to $F$, and the linearisation of $\mathrm{div}(df)+\kappa V_f$ at $f=f_*$ is an isomorphism from $C^{2,\alpha}(f_*^*TM)$ to $C^{0,\alpha}(f_*^*TM)$.
\end{lem}

\begin{proof}
Recall that $|V_f(x)|$ is the distance between the lifts of $f(x)$ and $f_1(x)$. For a given point $y$ in the universal cover of $M$, the gradient of the function $\frac12d(\cdot,y)^2$ at a point is minus the initial velocity of the geodesic from this point to $y$. It follows that $\mathrm{div}(df)+\kappa V_f=0$ is the Euler--Lagrange equation of
\begin{equation*}
\mathcal E(f)=\frac12\int_N\left(|df|^2+\kappa|V_f|^2\right)dV_g.
\end{equation*}

We show that $\mathcal E$ is strictly convex along geodesic homotopies. Let $f_\theta$ be a homotopy such that $\theta\mapsto f_\theta(x)$ is a geodesic for every $x$, and let $V=\partial_\theta f_\theta$. By \eqref{eq-jacobi}, $|df_\theta|^2$ is a convex function of $\theta$. Furthermore, since $K_h\leq0$, the Hessian comparison theorem says that $\Hess\frac12d(\cdot,y)^2\geq h$, and therefore
\begin{equation*}
\frac{d^2}{d\theta^2}\mathcal E(f_\theta)\geq\kappa\int_N|V|^2\,dV_g.
\end{equation*}

If $f$ is a solution with $t=0$ that is homotopic to $F$, then we take $f_\theta$ to be the geodesic homotopy from $f_*$ to $f$, which is defined in the same way as that from $f$ to $f_1$. The derivative of $\mathcal E(f_\theta)$ vanishes at $\theta=0$ and at $\theta=1$, as both maps are solutions, and we conclude that $V=0$ and $f=f_*$.

For the last statement, let $L$ be the linearisation at $f_*$. For a vector field $V$ along $f_*$, we take $f_\theta=\exp_{f_*}(\theta V)$ to obtain
\begin{equation*}
-\int_N\langle L(V),V\rangle\,dV_g=\frac{d^2}{d\theta^2}\Big|_{\theta=0}\mathcal E(f_\theta)\geq\kappa\int_N|V|^2\,dV_g.
\end{equation*}
In particular, the kernel of $L$ is trivial. Since $L$ is elliptic and self-adjoint, it is an isomorphism.
\end{proof}

By Proposition~\ref{prop-volume}, there is a constant $K\geq1$ such that every smooth solution $f$ of \eqref{eq-polar} with $t\in[0,t_0]$ that is homotopic to $F$ satisfies $|df|\leq K$. We also need to know that the images of these maps lie in a fixed compact set, which is not clear if $M$ is not compact. To see this, we multiply \eqref{eq-polar} by $V_f$ and integrate by parts. In the bases $e_a$ and $v_a$, $\A_t(df)$ maps $e_a$ to $(s_a+\rho)v_a$, which is zero if $s_a=0$, since then $\rho=0$ as well, and by \eqref{eq-V-bound} we obtain
\begin{equation*}
\kappa\int_N|V_f|^2\,dV_g=\int_N\langle\A_t(df),\nabla V_f\rangle\,dV_g\leq\int_N\sum_a(s_a+\rho)|df_1(e_a)|\,dV_g\leq C.
\end{equation*}
It follows that $|V_f|$ is bounded by a constant at some point of $N$. Since $f$ and $f_1$ are Lipschitz, with constants that do not depend on $f$, the distance $|V_f|$ between their lifts is then bounded on all of $N$. That is, $f$ stays within a fixed distance of $f_1$, and since $M$ is complete the images of all of these maps lie in a compact set $M_K\subset M$.

\subsection{Increasing $t$}

The bounds that we need are given by the following lemma, which we prove in Section~\ref{sec-apriori}.

\begin{lem}\label{lem-higher}
The solutions of \eqref{eq-polar} with $t\in[0,t_0]$ have the following properties.
\begin{itemize}
\item[(i)] For every integer $l\geq0$ there is a constant $C_l$ such that $|\nabla^ldf|\leq C_l$ on $N$ for every smooth solution $f$ that is homotopic to $F$.
\item[(ii)] Every solution of class $C^{2,\alpha}$ is smooth.
\end{itemize}
\end{lem}

Let $\mathcal X$ be the space of all maps $f:N\to M$ of class $C^{2,\alpha}$ that are homotopic to $F$. By the Cartan--Hadamard theorem, each of these can be written as $f(x)=\exp_{f_1(x)}(V(x))$ for a unique vector field $V$ along $f_1$, whose geodesics are those of the geodesic homotopy in the opposite direction. This identifies $\mathcal X$ with the Banach space $C^{2,\alpha}(f_1^*TM)$, and its tangent space at $f$ with $C^{2,\alpha}(f^*TM)$. For $t\in[0,t_0]$ and $f\in\mathcal X$ we put
\begin{equation*}
\Phi(t,f)=\mathrm{div}\left(\A_t(df)\right)+\kappa V_f,
\end{equation*}
which lies in $C^{0,\alpha}(f^*TM)$ and depends smoothly on $(t,f)$. At a zero of $\Phi$ we denote the linearisation with respect to $f$ by
\begin{equation*}
D_f\Phi(t,f):C^{2,\alpha}(f^*TM)\longrightarrow C^{0,\alpha}(f^*TM).
\end{equation*}

By Lemma~\ref{lem-start}, $(0,f_*)$ is the only zero of $\Phi$ with $t=0$, and $D_f\Phi(0,f_*)$ is an isomorphism.

\begin{lem}\label{lem-fredholm}
At every zero $(t,f)$ of $\Phi$, the operator $D_f\Phi(t,f)$ is Fredholm with index zero.
\end{lem}

\begin{proof}
By part (ii) of Lemma~\ref{lem-higher} the map $f$ is smooth, so $D_f\Phi(t,f)$ is a linear differential operator with smooth coefficients. In orthonormal bases, its principal symbol at a covector $\xi$ is $\sigma(\xi)v=D\A_t(df)[v\xi^t]\,\xi$. If $W=W_{df}$ is the matrix of Lemma~\ref{lem-centre}, then \eqref{eq-LH} and the bound $W\geq K^{-1}I$ imply
\begin{equation*}
\langle W\left((1-\theta)\sigma(\xi)v+\theta|\xi|^2v\right),v\rangle\geq K^{-1}|\xi|^2|v|^2\qquad\text{for all }\theta\in[0,1].
\end{equation*}
It follows that the operators $(1-\theta)D_f\Phi(t,f)+\theta\nabla^i\nabla_i$ are all elliptic, and therefore Fredholm with the same index, which is zero because the operator with $\theta=1$ is self-adjoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-existence}, assuming Lemma~\ref{lem-higher}]
Let $\mathcal Z$ be the set of all $(t,f)\in[0,t_0]\times\mathcal X$ with $\Phi(t,f)=0$. This set is compact by the Arzel\`a--Ascoli theorem, since by Lemma~\ref{lem-higher} all of the maps that appear in it are smooth with uniform bounds on their derivatives, and they stay within a fixed distance of $f_1$. We assume for a contradiction that there is no solution with $t=t_0$, that is, $t<t_0$ on $\mathcal Z$.

In order to make the linearisation surjective, for $c\in\R^d$ we consider the perturbed equation
\begin{equation}\label{eq-perturbed}
\Phi(t,f)+t\sum_{a=1}^dc_a\,Y_a(\cdot,f)=0,
\end{equation}
where $Y_a(x,y)$ is tangent to $M$ at $y$ and depends smoothly on $x\in N$ and $y\in M$. Note that the factor $t$ ensures that the equation does not change for $t=0$.

We claim that we can choose $d$ and $Y_1,\ldots,Y_d$ such that the derivative of the left-hand side with respect to $(f,c)$ is surjective at $c=0$ and every $(t,f)\in\mathcal Z$. For $(0,f_*)$ this is true for any choice by Lemma~\ref{lem-start}. If $(t,f)\in\mathcal Z$ with $t>0$, then by Lemma~\ref{lem-fredholm} the image of $D_f\Phi(t,f)$ has finite codimension. A complement is given by the kernel of the formal adjoint, which is a finite-dimensional space of smooth vector fields along $f$. Every smooth vector field along $f$ can be written as $Y(\cdot,f)$ for some $Y$ as above. This allows us to choose finitely many $Y_a$ such that the derivative is surjective at $(t,f)$ and at all nearby points. By compactness, finitely many $Y_a$ suffice for all of $\mathcal Z$.

By the implicit function theorem and Lemma~\ref{lem-fredholm}, the solutions $(t,f,c)$ of \eqref{eq-perturbed} in a neighbourhood of $\mathcal Z\times\{0\}$ now form a smooth manifold $\widetilde{\mathcal Z}$ of dimension $d+1$. We choose this neighbourhood such that $t<t_0$ there. The boundary of $\widetilde{\mathcal Z}$ then consists of the points with $t=0$, which are exactly the points $(0,f_*,c)$. Let $\mathcal W\subset\widetilde{\mathcal Z}$ be an open neighbourhood of $\mathcal Z\times\{0\}$ with compact closure. All of the points of $\widetilde{\mathcal Z}$ with $c=0$ lie in $\mathcal Z\times\{0\}$, and therefore $c\neq0$ on the compact set $\overline{\mathcal W}\setminus\mathcal W$. It follows that for $|c|$ sufficiently small the set
\begin{equation*}
\mathcal Z_c=\{(t,f):(t,f,c)\in\mathcal W\}
\end{equation*}
is compact and contains $(0,f_*)$.

By Sard's theorem, we can choose an arbitrarily small $c$ that is a regular value of the projection $(t,f,c)\mapsto c$ from $\mathcal W$ to $\R^d$. On the boundary this projection is a local diffeomorphism, so for this $c$ the set $\mathcal Z_c$ is a compact one-dimensional manifold whose only boundary point is $(0,f_*)$. This is impossible, as the number of boundary points of such a manifold is even.
\end{proof}

\subsection{Bounds on the derivatives}\label{sec-apriori}

It remains to prove Lemma~\ref{lem-higher}, for which we already have the bound $|df|\leq K$. For a system of equations one cannot in general expect that this and ellipticity imply a bound on the second derivatives, so we argue by contradiction instead. If the second derivatives were unbounded, then rescaling at the points where they are largest would produce a map between Euclidean spaces that has bounded gradient, solves $\mathrm{div}\left(\A_t(Df)\right)=0$, and is not affine. The term $\kappa V_f$ does not contribute to the limit, as it does not contain derivatives of $f$.

The argument has the same structure as the usual proof by contradiction of a coercivity estimate for a linear operator (see, for example, Proposition~3.2 of \cite{McCormick2026X}). There one takes a normalised sequence that violates the estimate and shows that it converges strongly, so that the limit is still normalised. This is a contradiction because the limit lies in the kernel of an operator, which is known to be trivial. Here it is the second derivative at the origin that is normalised, and in place of the trivial kernel we use the following theorem, which we prove in Sections~\ref{sec-liouville} and~\ref{sec-hessian}.

\begin{thm}\label{thm-liouville}
For $t\geq0$, every smooth solution $f:\R^n\to\R^m$ of $\mathrm{div}\left(\A_t(Df)\right)=0$ with bounded gradient is affine.
\end{thm}

To carry out this argument, we need to know that a bound on the second derivatives implies bounds on all higher derivatives. This follows from the usual Schauder estimates on small balls, where $df$ is almost constant, once we have multiplied the polar equation by a constant matrix $W_A$ as in Section~\ref{sec-centre}.

\begin{lem}\label{lem-interior}
For every integer $l\geq1$ there is a constant $C_l$ such that, for every $\Theta\geq1$, every smooth solution $f$ of \eqref{eq-polar} with $t\in[0,t_0]$ that is homotopic to $F$ and satisfies $|\nabla df|\leq\Theta$ on $N$ also satisfies
\begin{equation*}
|\nabla^ldf|\leq C_l\Theta^l\qquad\text{on }N.
\end{equation*}
\end{lem}

\begin{proof}
For a point $x_0\in N$, we consider $f$ on the ball about $x_0$ of radius $r=\varepsilon\Theta^{-1}$, where $\varepsilon\in(0,1]$ is a small constant that we will choose independently of $f$, $x_0$ and $\Theta$. In normal coordinates about $x_0$ and about $f(x_0)$, we put $\widehat f(y)=r^{-1}f(ry)$ for $|y|<1$. The harmonic map equation does not change if we multiply both metrics by the same constant, and neither does the equation $\mathrm{div}(\A_t(df))=0$. In the coordinates $y$, $\widehat f$ therefore solves
\begin{equation*}
\mathrm{div}\left(\A_t(d\widehat f)\right)+r\kappa V_f(ry)=0
\end{equation*}
with respect to the metrics $g_{ij}(ry)\,dy^idy^j$ and $h_{\beta\gamma}(rz)\,dz^\beta dz^\gamma$, where we use the components of $V_f$ in the normal coordinates about $f(x_0)$. Note that $V_f(x)$ is a smooth function of $x$ and of the lift of $f(x)$, and that it is bounded together with its derivatives as a function of these, because $f$ stays within a fixed distance of $f_1$. By the compactness of $N$ and $M_K$, the metrics differ from the Euclidean metrics by at most $Cr^2$ and have bounded derivatives of every order. With respect to these metrics $|\nabla d\widehat f|\leq r\Theta=\varepsilon$, and therefore $D\widehat f$ differs from the matrix $A=D\widehat f(0)$ by at most $C\varepsilon$, where $|A|\leq K$.

In these coordinates the polar equation is a quasilinear system
\begin{equation*}
\sum_{i,j}a^{ij}(y,\widehat f,D\widehat f)\,\partial_i\partial_j\widehat f+a^0(y,\widehat f,D\widehat f)=0,
\end{equation*}
where the $a^{ij}$ are $m\times m$ matrices and all coefficients are smooth functions of their arguments. If we multiply this system by the constant matrix $W_A$, then at $y=0$, where both metrics are Euclidean, it satisfies the Legendre--Hadamard condition with constant $K^{-1}$ by \eqref{eq-LH}. By continuity, it satisfies this condition with constant $\frac12K^{-1}$ on the whole unit ball for $\varepsilon$ sufficiently small, since $W_A$ is bounded by a constant depending only on $K$ and $n$. We can now apply the interior Schauder estimates for linear systems that satisfy the Legendre--Hadamard condition (see Section~5.5 of \cite{GiaquintaMartinazzi2012} and \cite{DouglisNirenberg1955}). Differentiating the system and applying these estimates repeatedly, we obtain bounds, independent of $f$, $x_0$ and $\Theta$, for the derivatives of $\widehat f$ of every order at the origin. Scaling back gives $|\nabla^ldf|\leq C_lr^{-l}=C_l\varepsilon^{-l}\Theta^l$ at $x_0$.
\end{proof}

\begin{lem}\label{lem-hessian-bound}
There is a constant $C$ such that every smooth solution $f$ of \eqref{eq-polar} with $t\in[0,t_0]$ that is homotopic to $F$ satisfies $|\nabla df|\leq C$ on $N$.
\end{lem}

\begin{proof}
We prove this by contradiction. To this end, suppose that there are solutions $f_j$ with $t=t_j\in[0,t_0]$ such that $\Theta_j=\max_N|\nabla df_j|\to\infty$, and let $x_j$ be a point where this maximum is attained. After passing to a subsequence, we can assume that $t_j\to t$. In normal coordinates about $x_j$ and about $f_j(x_j)$, we put
\begin{equation*}
\widehat f_j(y)=\Theta_jf_j(\Theta_j^{-1}y).
\end{equation*}
This is defined on any given ball in $\R^n$ for $j$ sufficiently large, since $|df_j|\leq K$ and $f_j(x_j)$ lies in the compact set $M_K$. As in the previous proof, $\widehat f_j$ solves the equation $\mathrm{div}(\A_{t_j}(d\widehat f_j))+\Theta_j^{-1}\kappa V_{f_j}=0$ with respect to metrics that converge to the Euclidean metrics, together with all derivatives, uniformly on compact sets, and the last term converges to zero in the same sense. With respect to these metrics $|d\widehat f_j|\leq K$, and $|\nabla d\widehat f_j|=1$ at the origin. Furthermore, Lemma~\ref{lem-interior} with $\Theta=\Theta_j$ implies $|\nabla^ld\widehat f_j|\leq C_l$ for every $l\geq1$.

By the Arzel\`a--Ascoli theorem, a subsequence of $\widehat f_j$ converges smoothly on compact sets to a map $\widehat f:\R^n\to\R^m$ with $\mathrm{div}(\A_t(D\widehat f))=0$, $|D\widehat f|\leq K$ and $|D^2\widehat f(0)|=1$. In particular, $\widehat f$ is not affine, which contradicts Theorem~\ref{thm-liouville}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem-higher}]
Part (i) follows from Lemmas~\ref{lem-interior} and~\ref{lem-hessian-bound}. For part (ii), note that if $f$ is a solution of class $C^{2,\alpha}$, then $df$ is close to a constant matrix $A$ in a small ball about any given point. If we now take $K$ to be a bound for $|df|$ and multiply the equation by $W_A$, then we obtain a quasilinear system that satisfies the Legendre--Hadamard condition, as in the proof of Lemma~\ref{lem-interior}. Solutions of class $C^{2,\alpha}$ of such a system are smooth, by the usual argument using difference quotients and the same Schauder estimates.
\end{proof}
\section{A Liouville theorem}\label{sec-liouville}

In this section we prove Theorem~\ref{thm-liouville}, up to a result on a scalar equation that we prove in Section~\ref{sec-hessian}. That is, we show that a smooth map $f:\R^n\to\R^m$ with bounded gradient is affine if it solves the polar equation with respect to the Euclidean metrics and without the term $\kappa V_f$,
\begin{equation}\label{eq-flat-polar}
\mathrm{div}\left(\A_t(Df)\right)=0.
\end{equation}
For $t=0$ this is immediate, since the partial derivatives of $f$ are then bounded harmonic functions. For $t>0$ they solve a system of equations to which Liouville's theorem does not apply directly. However, we can make use of the fact that for every $R>0$ the rescaled map
\begin{equation}\label{eq-rescaled}
f_R(x)=\frac{f(Rx)-f(0)}R
\end{equation}
is also a solution of \eqref{eq-flat-polar}, with the same bound on its gradient.

We first use the Bochner formula to show that if $f_R$ converges along a sequence $R\to\infty$, then the limit is affine. In other words, on large balls $f$ is close to an affine map, relative to the radius of the ball.

To conclude from this that $f$ itself is affine, we then consider the difference between $f$ and its best affine approximation on large balls. After rescaling and normalising, this difference converges to a solution of a linear elliptic system, which must be smooth. However, if $f$ is not affine then we can choose the radii in such a way that the limit is not differentiable at the origin.

\subsection{Comparison with affine maps}

Both of these steps require an estimate for $Df-A$ in terms of $f-\ell$, where $\ell$ is an affine map with $D\ell=A$. For harmonic functions this is the Caccioppoli inequality, which one obtains by multiplying $\Delta(f-\ell)=0$ by $\zeta^2(f-\ell)$, where $\zeta$ is a cut-off function, and integrating by parts. For \eqref{eq-flat-polar} we multiply by $\zeta^2W_A(f-\ell)$ instead, where $W_A$ is the constant matrix \eqref{eq-WA}, and use that the remainder $R_A(Df)$ in Lemma~\ref{lem-centre} is a divergence.

\begin{lem}\label{lem-cacc}
For $t\geq0$ and $K\geq1$, there is a constant $C_1$, depending only on $m$, $n$, $K$ and $t$, such that the following holds. If $f:B_R(x_0)\to\R^m$ is a smooth solution of \eqref{eq-flat-polar} with $|Df|\leq K$, and $\ell(x)=Ax+c$ is an affine map with $|A|\leq K$, then
\begin{equation}\label{eq-cacc}
\avint_{B_{R/2}(x_0)}|Df-A|^2dx\leq\frac{C_1}{R^2}\avint_{B_R(x_0)}|f-\ell|^2dx.
\end{equation}
\end{lem}

\begin{proof}
Let $w=f-\ell$ and let $0\leq\zeta\leq1$ be a cut-off function supported in $B_R(x_0)$ with $\zeta=1$ on $B_{R/2}(x_0)$ and $|\nabla\zeta|\leq4/R$. The matrix $W_A\left(\A_t(Df)-\A_t(A)\right)$ is divergence free and bounded by $C|Dw|$, and integrating by parts we obtain
\begin{equation}\label{eq-boundary-test}
\int\zeta^2W_A\left(\A_t(Df)-\A_t(A)\right):Dw\,dx\leq C\int\zeta|\nabla\zeta||w||Dw|\,dx.
\end{equation}
By Lemma~\ref{lem-centre}, the left-hand side is at least
\begin{equation*}
K^{-1}\int\zeta^2|Dw|^2\,dx+\beta_A\int\zeta^2R_A(Df)\,dx,
\end{equation*}
where $0\leq\beta_A\leq2t$, and we only have to show that the last integral is bounded by the right-hand side of \eqref{eq-boundary-test} as well.

With $H=E^tDw$ we can write $E^tDf=P_A+H$, and \eqref{eq-remainder} becomes
\begin{equation*}
R_A(Df)=\det(P_A+H)-\det P_A-\cof P_A:H=\int_0^1\left(\cof(P_A+\theta H)-\cof P_A\right):H\,d\theta.
\end{equation*}
Note that $P_A+\theta H$ is the derivative of the map $E^t(\ell+\theta w)$ from $B_R(x_0)$ to $\R^n$, and the matrix of cofactors of the derivative of such a map is divergence free (see Section~8.1.4 of \cite{Evans2010}). Furthermore, $\cof(P_A+\theta H)-\cof P_A$ is bounded by $C|Dw|$, and we can integrate by parts as before. In total this gives
\begin{equation*}
K^{-1}\int\zeta^2|Dw|^2\,dx\leq C\int\zeta|\nabla\zeta||w||Dw|\,dx,
\end{equation*}
and \eqref{eq-cacc} follows from the Cauchy--Schwarz inequality.
\end{proof}

\subsection{Limits of solutions}

Equation \eqref{eq-flat-polar} is nonlinear in $Df$, so we need strong convergence of the gradients to pass to the limit along a sequence of solutions. This also follows from Lemma~\ref{lem-cacc}, because near almost every point the limit is close to an affine map.

\begin{lem}\label{lem-strong}
Let $f_j:\R^n\to\R^m$ be smooth solutions of \eqref{eq-flat-polar} with $|Df_j|\leq K$ that converge locally uniformly to a map $f_0$. Then $Df_j\to Df_0$ in $L^2_{\rm loc}$, and $f_0$ is a solution of \eqref{eq-flat-polar} in the sense of distributions.
\end{lem}

\begin{proof}
The limit $f_0$ is Lipschitz with $|Df_0|\leq K$ almost everywhere. After passing to a subsequence, the bounded functions $|Df_j-Df_0|^2$ converge weakly-star in $L^\infty$ to a function $q\geq0$, and it suffices to show that $q=0$ almost everywhere. Almost every $x\in\R^n$ is a Lebesgue point of $Df_0$ and of $q$ at which $f_0$ is differentiable. For such a point we apply Lemma~\ref{lem-cacc} to $f_j$ on $B_r(x)$, with $A=Df_0(x)$ and $\ell(y)=f_0(x)+A(y-x)$, and let $j\to\infty$ to obtain
\begin{equation*}
\avint_{B_{r/2}(x)}q\,dy\leq\frac{2C_1}{r^2}\avint_{B_r(x)}|f_0-\ell|^2\,dy+2\avint_{B_{r/2}(x)}|Df_0-A|^2\,dy.
\end{equation*}
As $r\to0$, both terms on the right-hand side tend to zero by the choice of $x$, and we conclude that $q(x)=0$.

Finally, we also have $\A_t(Df_j)\to\A_t(Df_0)$ in $L^2_{\rm loc}$, and we can pass to the limit in the equation.
\end{proof}

\subsection{Affine approximation on large balls}

Now let $f$ be a smooth solution of \eqref{eq-flat-polar} on $\R^n$ with bounded gradient. Then $\tau\leq\sqrt n|Df|$ is bounded, and Proposition~\ref{prop-bochner}, which also applies to maps between Euclidean spaces, says that
\begin{equation}\label{eq-flat-bochner}
\Delta(\tau+\rho)\geq c_0\,|\partial_iP_{kj}-\partial_jP_{ki}|^2
\end{equation}
in the sense of distributions, where $c_0>0$ depends only on $n$ and the bound for $|Df|$. In particular, $\tau+\rho$ is a bounded subharmonic function. This does not imply that it is constant, but its average over the ball of radius $R$ about a given point is nondecreasing in $R$, and therefore converges as $R\to\infty$. This average plays the role of a monotone quantity along a geometric flow. Since it converges, the right-hand side of \eqref{eq-flat-bochner} must vanish in the limit when we rescale $f$ as in \eqref{eq-rescaled}, and the limit is a solution for which $\tau+\rho$ is constant.

The key to the argument is that this also determines $P$ in the limit.

If $\tau+\rho$ is equal to a constant $a$, then \eqref{eq-flat-bochner} implies $\partial_iP_{kj}=\partial_jP_{ki}$. That is, $P$ is the Hessian of a convex function $\varphi$, and we are left with a single equation for $\varphi$,
\begin{equation}\label{eq-hess-hyp}
\Delta\varphi+t\,b\left(\det D^2\varphi\right)=a.
\end{equation}

In Section~\ref{sec-hessian} we prove the following, where we cannot assume that the Hessian of $\varphi$ is continuous, since the rescaled maps converge to a map that is only Lipschitz.

\begin{prop}\label{prop-hessian}
For $t\geq0$ and $a\in\R$, let $\varphi$ be a convex function on $\R^n$ whose gradient is Lipschitz and which satisfies \eqref{eq-hess-hyp} almost everywhere. Then $\varphi$ is a quadratic polynomial.
\end{prop}

We measure how close $f$ is to an affine map on the ball $B_R$ of radius $R$ about the origin by
\begin{equation}\label{eq-excess}
E(f,R)=\frac1R\inf_{\ell\text{ affine}}\left(\avint_{B_R}|f-\ell|^2\,dx\right)^{1/2}.
\end{equation}
The infimum is attained by the orthogonal projection of $f$ to the affine maps in $L^2(B_R)$, and the factor $1/R$ ensures that $E(f,R)=E(f_R,1)$.

\begin{lem}\label{lem-blowdown}
If $f$ is a smooth solution of \eqref{eq-flat-polar} on $\R^n$ with bounded gradient, then $E(f,R)\to0$ as $R\to\infty$.
\end{lem}

\begin{proof}
We show that every sequence $R_j\to\infty$ has a subsequence along which $E(f,R_j)\to0$. The maps $f_j=f_{R_j}$ are uniformly Lipschitz with $f_j(0)=0$, and after passing to a subsequence they converge locally uniformly to a Lipschitz map $f_0$, with $Df_j\to Df_0$ in $L^2_{\rm loc}$ by Lemma~\ref{lem-strong}. Since $E(f,R_j)=E(f_j,1)\to E(f_0,1)$, we only have to show that $f_0$ is affine.

Let $a$ be the limit of the averages of $\tau+\rho$ over $B_R$ as $R\to\infty$. Since $\tau+\rho$ is bounded, its averages over the balls $B_R(z)$ about any other point $z$ have the same limit, and by the mean value inequality they are at least $(\tau+\rho)(z)$. That is, we have $\tau+\rho\leq a$ on $\R^n$. We now write $P_j$, $\tau_j$ and $\rho_j$ for the quantities corresponding to $f_j$. Since $Df_j(x)=Df(R_jx)$, the function $\tau_j+\rho_j$ is at most $a$, and its average over any fixed ball about the origin converges to $a$, which means that $\tau_j+\rho_j\to a$ in $L^1_{\rm loc}$. Multiplying \eqref{eq-flat-bochner} for $f_j$ by a smooth function $\zeta\geq0$ with compact support and integrating by parts, we obtain
\begin{equation*}
c_0\int\zeta\,|\partial_i(P_j)_{kl}-\partial_l(P_j)_{ki}|^2dx\leq\int(\tau_j+\rho_j)\Delta\zeta\,dx\longrightarrow a\int\Delta\zeta\,dx=0.
\end{equation*}
That is, the term that gives the monotonicity vanishes in the limit. By continuity, we also have $P_j\to P_0$ in $L^2_{\rm loc}$, where $P_0$ is the matrix corresponding to $f_0$, and we conclude that
\begin{equation*}
\partial_i(P_0)_{kl}=\partial_l(P_0)_{ki}\qquad\text{and}\qquad\tr P_0+t\,b(\det P_0)=a,
\end{equation*}
where the first equation holds in the sense of distributions and the second almost everywhere.

By the first equation, $P_0$ is the Hessian of a convex function with Lipschitz gradient, and by the second and Proposition~\ref{prop-hessian}, $P_0$ is constant. This means that \eqref{eq-flat-polar} is linear for $f_0$, and by Lemma~\ref{lem-strong} and \eqref{eq-flux} each component of $f_0$ is a weak solution of
\begin{equation*}
\sum_{i,j}\left(I+t\,b(\det P_0)P_0^{-1}\right)_{ij}\partial_i\partial_jf_0^\alpha=0,
\end{equation*}
where the second term does not appear if $\det P_0=0$. After a linear change of coordinates this is Laplace's equation, and $f_0$ is affine by Liouville's theorem, as its derivatives are bounded.
\end{proof}

\subsection{Proof of the Liouville theorem}

Now we are in a position to prove Theorem~\ref{thm-liouville}, by an argument similar to the usual proof of partial regularity for elliptic systems (see, for example, \cite{GiaquintaMartinazzi2012}), except that we consider large balls instead of small ones.

\begin{proof}[Proof of Theorem~\ref{thm-liouville}]
We argue by contradiction and suppose that $f$ is not affine. Then there is $R_0>0$ such that $E(f,R)>0$ for every $R\geq R_0$. Let $\varepsilon_j$ be a sequence that decreases to zero with $\varepsilon_1<E(f,R_0)$. Since $E(f,R)$ is continuous in $R$ and tends to zero by Lemma~\ref{lem-blowdown}, there is a smallest radius $R_j\geq R_0$ with $E(f,R_j)=\varepsilon_j$. We then have $R_j\to\infty$, and
\begin{equation}\label{eq-min-scale}
E(f,rR_j)\geq\varepsilon_j\qquad\text{for all }r\in(0,1)\text{ with }rR_j\geq R_0.
\end{equation}
As before we write $f_j=f_{R_j}$ and let $\ell_j(x)=A_jx+c_j$ be the affine map that attains the infimum in \eqref{eq-excess} for $f_j$ and $R=1$. The normalised differences
\begin{equation*}
v_j=\frac{f_j-\ell_j}{\varepsilon_j}
\end{equation*}
satisfy $\avint_{B_1}|v_j|^2\,dx=1$. Integrating by parts, one can check that $A_j$ is the average of $Df_j$ on $B_1$ with weight $1-|x|^2$. In particular $|A_j|\leq K$, where $K$ is a bound for $|Df|$, so we can apply Lemma~\ref{lem-cacc} to obtain
\begin{equation*}
\avint_{B_{1/2}}|Dv_j|^2\,dx\leq C_1\avint_{B_1}|v_j|^2\,dx=C_1.
\end{equation*}
After passing to a subsequence, $A_j$ converges to a matrix $A$, and $v_j$ converges to a map $v$ weakly in $W^{1,2}(B_{1/2})$ and strongly in $L^2(B_{1/2})$.

To show that $v$ solves a linear equation, note that $Df_j=A_j+\varepsilon_jDv_j$ is bounded, and by Taylor's theorem we have
\begin{equation*}
\A_t(Df_j)=\A_t(A_j)+\varepsilon_jD\A_t(A_j)[Dv_j]+O\left(\varepsilon_j^2|Dv_j|^2\right).
\end{equation*}
The left-hand side and the first term on the right-hand side are divergence free. Taking the divergence, dividing by $\varepsilon_j$ and letting $j\to\infty$, we conclude that $\mathrm{div}\left(D\A_t(A)[Dv]\right)=0$ on $B_{1/2}$ in the sense of distributions. By \eqref{eq-LH}, this is a linear system with constant coefficients that satisfies the Legendre--Hadamard condition once we multiply it by $W_A$, and by elliptic regularity $v$ is smooth on $B_{1/2}$ (see Corollary~4.12 of \cite{GiaquintaMartinazzi2012}).

Adding an affine map does not change $E$, so by the choice of $R_j$ and \eqref{eq-min-scale} we have, for every $r\in(0,\frac12)$ and $j$ sufficiently large,
\begin{equation*}
E(v_j,r)=\frac{E(f_j,r)}{\varepsilon_j}=\frac{E(f,rR_j)}{\varepsilon_j}\geq1.
\end{equation*}
As $v_j\to v$ in $L^2(B_{1/2})$, we can let $j\to\infty$ to obtain $E(v,r)\geq1$ for every $r\in(0,\frac12)$. On the other hand, $v$ is differentiable at the origin, and comparing it with its first order Taylor polynomial we see that $E(v,r)\to0$ as $r\to0$, which is a contradiction.
\end{proof}
\section{Rigidity of a Hessian equation}\label{sec-hessian}

In this section we prove Proposition~\ref{prop-hessian}, which completes the proof of Theorem~\ref{thm-liouville}, and with it the proof that the polar equation has solutions. Recall that $\varphi$ is a convex function on $\R^n$ with
\begin{equation}\label{eq-hess-again}
0\leq D^2\varphi\leq KI\qquad\text{and}\qquad\Delta\varphi+t\,b\left(\det D^2\varphi\right)=a
\end{equation}
almost everywhere, for some $K\geq1$, and that we have to show that $D^2\varphi$ is constant.

For $t=0$ the second derivatives of $\varphi$ are bounded harmonic functions, and this is Liouville's theorem. For $t>0$ we would like to use the theorem of Evans and Krylov, which provides an interior bound for the H\"older norm of $D^2\varphi$ if the left-hand side of the equation is a convex or a concave function of $D^2\varphi$. The equation does not change if we replace $\varphi(x)$ by $R^{-2}\varphi(Rx)$, and by applying the bound on larger and larger balls we could conclude that $D^2\varphi$ is constant, just as one obtains Liouville's theorem from the interior gradient bound for harmonic functions. However, the left-hand side of our equation is neither convex nor concave. For example, near $D^2\varphi=I$ it is strictly convex in the direction of $I$ and strictly concave in the direction of $\diag(1,-1,0,\ldots,0)$.

The idea is to write the left-hand side as a function of the inverse of the Hessian instead, and it turns out that this function is convex. Indeed, for a positive definite matrix $X$ both $\tr X^{-1}$ and $-\log\det X$ are convex functions of $X$. Since $b$ and the exponential function are convex and nondecreasing, it follows that
\begin{equation*}
\tr X^{-1}+t\,b\left(\det X^{-1}\right)
\end{equation*}
is a convex function of $X$ as well. Furthermore, the inverse of the Hessian of a uniformly convex function $\psi$ is again a Hessian, namely that of the Legendre transform $\psi^*$ of $\psi$, which is the convex function whose gradient is the inverse of the map $\nabla\psi$ from $\R^n$ to itself. This is the same transform that takes a Lagrangian to the corresponding Hamiltonian.

\subsection{The equation for the Legendre transform}

We first add a small multiple of the identity to $D^2\varphi$, which may have zero eigenvalues. Specifically, we put
\begin{equation*}
\psi(x)=\varphi(x)+\frac\mu2|x|^2,\qquad\mu=\frac14K^{1-n},
\end{equation*}
so that $\mu I\leq D^2\psi\leq(K+\mu)I$ almost everywhere. It follows that $\nabla\psi$ is a bijection of $\R^n$ that is Lipschitz and has a Lipschitz inverse, and that this inverse is the gradient of the Legendre transform
\begin{equation*}
\psi^*(y)=\max_{x\in\R^n}\left(x\cdot y-\psi(x)\right)
\end{equation*}
(see Section~26 of \cite{Rockafellar1970}). Differentiating $\nabla\psi^*(\nabla\psi(x))=x$, which we can do almost everywhere as both maps are Lipschitz, we see that for almost every $y$
\begin{equation*}
X(y)=D^2\psi^*(y)=\left(D^2\varphi(x)+\mu I\right)^{-1},\qquad y=\nabla\psi(x).
\end{equation*}

In terms of $X$, \eqref{eq-hess-again} says that almost everywhere
\begin{equation}\label{eq-dual}
X\in\mathcal P=\left\{X=X^t:(K+\mu)^{-1}I\leq X\leq\mu^{-1}I\right\}\qquad\text{and}\qquad G(X)=a,
\end{equation}
where
\begin{equation*}
G(X)=\tr P_X+t\,b\left(\det P_X\right),\qquad P_X=X^{-1}-\mu I.
\end{equation*}
We have to check that adding the multiple of the identity has not destroyed the convexity.

\begin{lem}\label{lem-G-convex}
The function $G$ is convex on $\mathcal P$, and there are constants $0<\lambda\leq\Lambda$ such that $\lambda I\leq-DG(X)\leq\Lambda I$ for all $X\in\mathcal P$.
\end{lem}

\begin{proof}
The derivative of $P_X$ in the direction of a symmetric matrix $H$ is $-X^{-1}HX^{-1}$, so
\begin{equation*}
-DG(X)=X^{-1}\left(I+t\,b'(\det P_X)\cof P_X\right)X^{-1}.
\end{equation*}
For $X\in\mathcal P$ we have $0\leq P_X\leq KI$ and $\mu I\leq X^{-1}\leq(K+\mu)I$, and the bounds follow with $\lambda=\mu^2$.

The second derivative of $\tr X^{-1}$ in the direction $H$ is $2\tr(X^{-1}HX^{-1}HX^{-1})\geq0$. For the other term we can assume $\det P_X\geq\frac14$, as otherwise $b'$ and $b''$ vanish. The eigenvalues of $P_X$ are at most $K$, so each of them is then at least $\frac14K^{1-n}=\mu$. In terms of the eigenvalues $x_1,\ldots,x_n$ of $X$, this says that $x_a^{-1}-\mu\geq\mu$, that is, $\mu x_a\leq1-\mu x_a$. Using that
\begin{equation*}
\log\det P_X=\log\det(I-\mu X)-\log\det X,
\end{equation*}
we see that in an orthonormal basis of eigenvectors of $X$ the second derivative of this function in the direction $H$ is
\begin{equation*}
\sum_{a,c}\left(\frac1{x_ax_c}-\frac{\mu^2}{(1-\mu x_a)(1-\mu x_c)}\right)H_{ac}^2\geq0.
\end{equation*}
As $b$ and the exponential function are convex and nondecreasing, it follows that the second derivatives of $b(\det P_X)$ are nonnegative, and therefore $G$ is convex on $\mathcal P$.
\end{proof}

\subsection{Applying the theorem of Evans and Krylov}\label{sec-evans-krylov}

With the preliminaries out of the way, we now show that $X$ is constant. We use the theorem of Evans and Krylov for this, although it is not strictly necessary. One can instead apply the weak Harnack inequality (Theorem~9.22 of \cite{GilbargTrudinger}) to the second difference quotients of $\psi^*$ on large balls, which requires less machinery but is more tedious.

\begin{proof}[Proof of Proposition~\ref{prop-hessian}]
The theorem of Evans and Krylov is usually stated for functions that are convex on the space of all symmetric matrices, while $G$ is only convex on $\mathcal P$. We therefore replace $G$ by the supremum of its supporting affine functions,
\begin{equation*}
\widehat G(X)=\sup_{Y\in\mathcal P}\left(G(Y)+DG(Y):(X-Y)\right).
\end{equation*}
This is a convex function on the space of all symmetric matrices, and by Lemma~\ref{lem-G-convex} it is equal to $G$ on $\mathcal P$. Furthermore, for every symmetric matrix $H\geq0$ we have
\begin{equation*}
\lambda\tr H\leq\widehat G(X)-\widehat G(X+H)\leq\Lambda\tr H,
\end{equation*}
because this is true for each of the affine functions. In other words, $\widehat G(D^2u)=a$ is a uniformly elliptic equation, and since $\widehat G$ is convex we can apply the theorem of Evans and Krylov (see Theorem~6.6 of \cite{CaffarelliCabre1995}). It says that there are constants $\alpha\in(0,1)$ and $C$ such that every solution $u$ on the unit ball with $|u|\leq\mu^{-1}$ satisfies
\begin{equation}\label{eq-evans-krylov}
|D^2u(y)-D^2u(y')|\leq C|y-y'|^\alpha\qquad\text{for }|y|,|y'|\leq\frac12.
\end{equation}
Note that it is enough for this that $\nabla u$ is Lipschitz and that the equation holds almost everywhere, since $u$ is then also a solution in the viscosity sense by Bony's maximum principle \cite{Lions1983}.

For $R>0$ we apply this to the function
\begin{equation*}
u_R(y)=\frac1{R^2}\left(\psi^*(Ry)-\psi^*(0)-R\,y\cdot\nabla\psi^*(0)\right),
\end{equation*}
whose Hessian at $y$ is $X(Ry)$. By \eqref{eq-dual} it satisfies $\widehat G(D^2u_R)=a$ almost everywhere, and since $0\leq X\leq\mu^{-1}I$ we have $|u_R|\leq\mu^{-1}$ on the unit ball. In terms of $X$, \eqref{eq-evans-krylov} then says that
\begin{equation*}
|X(y)-X(y')|\leq CR^{-\alpha}|y-y'|^\alpha\qquad\text{for }|y|,|y'|\leq\frac R2.
\end{equation*}
As $C$ does not depend on $R$, we can let $R\to\infty$ to conclude that $X$ is constant, and therefore $D^2\varphi=X^{-1}-\mu I$ is constant as well.
\end{proof}
\section{Equality in the volume comparison}\label{sec-equality}

In this section we consider the case of equality in Theorems~\ref{thm-main} and~\ref{thm-einstein} and prove the two corollaries. Except in the proofs of the corollaries and in the last subsection, we suppose that
\begin{equation}\label{eq-equality}
\Vmin(F)=\Vol_g(N).
\end{equation}

One may expect to find the isometric immersion as a limit of solutions of the polar equation as $t\to\infty$. However, \eqref{eq-key} only bounds the volume stretch of these solutions, while our bound for their differentials grows with $t$.

We therefore use other maps homotopic to $F$, for which all singular values of the differential are close to one on most of $N$. Such maps are constructed in \cite{BCG1999}, but as the construction requires a lower bound on the Ricci curvature of $g$, we first show that $g$ is Einstein. For maps of nonzero degree we can then also apply the rigidity theorem of Besson, Courtois and Gallot directly, which completes the proof of Schoen's conjecture.

\subsection{The Einstein condition}\label{sec-einstein-condition}

Since $\Vmin(F)$ does not depend on the metric on $N$, \eqref{eq-main} and \eqref{eq-equality} say that $g$ has the least volume among all metrics on $N$ with scalar curvature at least $-n(n-1)$. To see that $g$ is then Einstein, we vary $g$ in the direction of an arbitrary symmetric $2$-tensor $\eta$. The metrics $g_\theta=g+\theta\eta$ need not satisfy \eqref{eq-scal-bound}, but we can correct this by a conformal change, for which we use Lemma~4.1 of \cite{McCormick2026}.

Specifically, we apply this lemma to $g_\theta$ and the function $\psi_\theta=\scal_{g_\theta}-\scal_g$, which is bounded by $C|\theta|$. For $|\theta|$ sufficiently small it provides a function $w>0$ such that the metric $\widehat g_\theta=w^{4/(n-2)}g_\theta$ satisfies
\begin{equation*}
\scal_{\widehat g_\theta}+n(n-1)=w^{-4/(n-2)}\left(\scal_{g_\theta}+n(n-1)-\psi_\theta\right)=w^{-4/(n-2)}\left(\scal_g+n(n-1)\right)\geq0
\end{equation*}
and
\begin{equation*}
2(n-1)\left(\Vol_{\widehat g_\theta}(N)-\Vol_{g_\theta}(N)\right)\leq-\int_N\psi_\theta\,dV_{g_\theta}+C\theta^2.
\end{equation*}
Since $g$ has the least volume, we have $\Vol_{\widehat g_\theta}(N)\geq\Vol_g(N)$ and obtain
\begin{equation*}
2(n-1)\left(\Vol_{g_\theta}(N)-\Vol_g(N)\right)-\int_N\psi_\theta\,dV_{g_\theta}\geq-C\theta^2.
\end{equation*}

By the usual formulas for the first variation of the volume and of the scalar curvature, the left-hand side is equal to
\begin{equation*}
\theta\int_N\langle\Ric_g+(n-1)g,\eta\rangle\,dV_g+O(\theta^2),
\end{equation*}
as the terms of the variation of the scalar curvature that contain derivatives of $\eta$ integrate to zero. Both $\eta$ and the sign of $\theta$ are arbitrary, and therefore
\begin{equation}\label{eq-einstein}
\Ric_g=-(n-1)g.
\end{equation}

This also proves the statement about equality in Theorem~\ref{thm-einstein}.

\subsection{Nonzero degree and Schoen's conjecture}\label{sec-degree-schoen}

The two corollaries follow from \eqref{eq-main}, \eqref{eq-einstein} and the following theorem, which is Corollary~1.4 of \cite{BCG1999}.

\begin{thmnonumber}[Besson--Courtois--Gallot]
Let $(N^n,g)$ and $(M^n,h)$ be closed oriented Riemannian manifolds of the same dimension $n\geq3$, with $\Ric_g\geq-(n-1)g$ and $K_h\leq-1$. Then every continuous map $F:N\to M$ satisfies $\Vol_g(N)\geq|\deg F|\,\Vol_h(M)$, and if equality holds then $F$ is homotopic to a Riemannian covering.
\end{thmnonumber}

\begin{proof}[Proof of Corollary~\ref{cor-degree}]
A smooth map $f$ homotopic to $F$ satisfies $f^*dV_h=\det(df)\,dV_g$, where the determinant is taken in oriented orthonormal bases and $|\det(df)|$ is the volume stretch of $f$. Integrating over $N$ and taking the infimum over all such maps, we obtain
\begin{equation*}
|\deg F|\,\Vol_h(M)\leq\Vmin(F)\leq\Vol_g(N),
\end{equation*}
where the second inequality is \eqref{eq-main}.

If equality holds in \eqref{eq-degree} then $\Vmin(F)=\Vol_g(N)$, and therefore $g$ satisfies \eqref{eq-einstein} and $F$ is homotopic to a Riemannian covering by the theorem above. In particular, $g$ is the pull-back of $h$ by a covering and $K_g\leq-1$. Since the Ricci curvature of $g$ is $-(n-1)$ in every direction, $g$ must then have sectional curvature $-1$, and so does $h$.

Conversely, if $F$ is homotopic to a Riemannian covering then equality holds, since the covering has $|\deg F|$ sheets.
\end{proof}

The last statement of Theorem~\ref{thm-einstein} follows in the same way, since we did not use the curvature of $h$ to show that $|\deg F|\,\Vol_h(M)\leq\Vmin(F)$.

\begin{proof}[Proof of Corollary~\ref{cor-schoen}]
If $M$ is orientable, we simply apply Corollary~\ref{cor-degree} to the identity map. In the case of equality the identity map is homotopic to a Riemannian covering $\psi:(M,g)\to(M,h)$ with one sheet, that is, a diffeomorphism with $g=\psi^*h$.

If $M$ is not orientable, we apply this to the orientation double cover of $M$ with the lifted metrics, and obtain \eqref{eq-schoen} because both volumes are doubled. In the case of equality $g$ and $h$ both have sectional curvature $-1$, and by Mostow's rigidity theorem (Corollary~12.2 of \cite{Mostow1968}) the identity map of $M$ is homotopic to an isometry from $(M,g)$ to $(M,h)$. The converse is immediate.
\end{proof}

\subsection{Barycentre maps}

We now return to general maps $F$ that satisfy \eqref{eq-equality}, where from now on $K_h\leq-1$. If $m>n$ or $M$ is not compact, then the theorem above does not apply, and the other rigidity statements in \cite{BCG1999,Gallot1998} do not cover this case in general (for example, the one in part (ii) of Theorem~1.10 of \cite{BCG1999} allows different dimensions, but assumes that the domain has negative sectional curvature).

However, the construction of the maps in \cite{BCG1995,BCG1999} only requires that $\Ric_g\geq-(n-1)g$. The idea is to replace the value of a given map at $x$ by a weighted centre of mass of its values at all points $z$, with a weight that decreases exponentially in the distance from $x$ to $z$. The resulting maps are known as barycentre maps.

It will be convenient to work on the universal covers $\widetilde N$ of $N$ and $\widetilde M$ of $M$, where we also write $g$ and $h$ for the lifted metrics and $d$ for their distance functions. Let $u_*:\widetilde N\to\widetilde M$ be a lift of a fixed smooth map homotopic to $F$, and note that for each $\gamma\in\pi_1(N)$, acting on $\widetilde N$ as a deck transformation, $u_*\circ\gamma$ is also a lift of this map. This means that there is a unique deck transformation $\varrho(\gamma)$ of $\widetilde M$ with
\begin{equation}\label{eq-equivariant}
u_*(\gamma x)=\varrho(\gamma)u_*(x)\qquad\text{for all }x\in\widetilde N.
\end{equation}

We call a map $u:\widetilde N\to\widetilde M$ \emph{equivariant} if \eqref{eq-equivariant} holds with $u$ in place of $u_*$. By lifting homotopies we see that every map homotopic to $F$ has an equivariant lift. Conversely, every continuous equivariant map descends to a map homotopic to $F$, since the geodesic homotopy from $u_*$ consists of equivariant maps.

For $s>n-1$ and $x\in\widetilde N$, the weight is the probability measure on $\widetilde N$ given by
\begin{equation*}
d\nu_{s,x}(z)=\frac{e^{-s\,d(x,z)}\,dV_g(z)}{\int_{\widetilde N}e^{-s\,d(x,w)}\,dV_g(w)}.
\end{equation*}
Here is where we use \eqref{eq-einstein}, since by the Bishop--Gromov inequality a ball of radius $R\geq1$ in $\widetilde N$ then has volume at most $Ce^{(n-1)R}$. In particular, the denominator and the integral of $d(x,z)$ with respect to $\nu_{s,x}$ are finite for $s>n-1$.

Note that $|d(x,z)-d(x',z)|\leq d(x,x')$, so the weights for two points $x,x'\in\widetilde N$ are related by
\begin{equation}\label{eq-ratio}
e^{-2s\,d(x,x')}\leq\frac{d\nu_{s,x'}}{d\nu_{s,x}}\leq e^{2s\,d(x,x')}.
\end{equation}

We will define the centre of mass as the minimum point of a convex function on $\widetilde M$. To this end, for $y\in\widetilde M$ we write $r_y=d(\cdot,y)$ and consider the function $\cosh r_y$. If $\widetilde M$ is hyperbolic space then this is a static potential, whose Hessian is equal to $\cosh(r_y)h$. In general, the Hessian comparison theorem for $K_h\leq-1$ says that $\Hess r_y(V,V)\geq\coth(r_y)\left(|V|^2-\langle\nabla r_y,V\rangle^2\right)$ away from $y$, and it follows that
\begin{equation}\label{eq-static}
\Hess\cosh r_y\geq\cosh(r_y)\,h
\end{equation}
on all of $\widetilde M$.

For some intuition, suppose that $\widetilde M$ is hyperbolic space and consider finitely many points $y_i$ with masses $m_i>0$. In the hyperboloid model, where hyperbolic space is a hypersurface in Minkowski space, $\cosh r_y(p)$ is simply $-\langle p,y\rangle$. The sum of the functions $m_i\cosh r_{y_i}$ is then $-\langle p,E\rangle$ with $E=\sum_im_iy_i$. This is smallest where $p$ is a multiple of $E$, that is, at the centre of mass in the sense of special relativity, and the minimum is the mass $\left(-\langle E,E\rangle\right)^{1/2}$ of the energy--momentum vector $E$.

In our case the points are $u_*(z)$, $z\in\widetilde N$, with the weight $\nu_{s,x}$. However, the integral of $\cosh r_{u_*(z)}$ need not converge, since the distance between $u_*(x)$ and $u_*(z)$ can be a large multiple of $d(x,z)$. We therefore take the average of the logarithms instead. The function
\begin{equation*}
\ell_y=\log\cosh r_y
\end{equation*}
is smooth and differs from the distance to $y$ by at most $\log2$, and we have $|\nabla\ell_y|=\tanh r_y<1$. Dividing \eqref{eq-static} by $\cosh r_y$ we obtain, for every tangent vector $V$,
\begin{equation}\label{eq-hess-ell}
\Hess\ell_y(V,V)\geq|V|^2-\langle\nabla\ell_y,V\rangle^2.
\end{equation}

We also need to bound $\Hess\ell_y$ from above, which is possible on compact sets although we have no lower bound for the curvature of $M$. That is, for every compact set $\Omega'\subset\widetilde M$ there is a constant $C$ such that
\begin{equation}\label{eq-hess-upper}
|\Hess\ell_y|\leq C\quad\text{on }\Omega',\text{ for all }y\in\widetilde M.
\end{equation}
For $p\in\Omega'$ and $d(p,y)\leq1$ this is clear, as $y$ then lies in a compact set. If $d(p,y)>1$, let $w$ be the point at distance one from $p$ on the geodesic from $p$ to $y$. By the triangle inequality we have $\ell_y\leq\log\cosh\left(d(\cdot,w)+d(w,y)\right)$, with equality at $p$, and therefore the Hessian of $\ell_y$ at $p$ is at most that of the right-hand side. This is bounded, as $w$ lies in a compact set and the first two derivatives of $\log\cosh$ are at most one.

We now let
\begin{equation}\label{eq-potential}
\Phi_{s,x}(p)=\int_{\widetilde N}\ell_{u_*(z)}(p)\,d\nu_{s,x}(z),\qquad p\in\widetilde M.
\end{equation}

\begin{lem}\label{lem-potential}
The function $\Phi_{s,x}$ has a unique minimum point $B_s(x)$, and the map $B_s:\widetilde N\to\widetilde M$ is $C^1$ and equivariant.
\end{lem}

\begin{proof}
The integral \eqref{eq-potential} is finite because $u_*$ is Lipschitz, and by \eqref{eq-hess-upper} we can differentiate twice under the integral. By \eqref{eq-hess-ell} and $|\nabla\ell_y|<1$, the Hessian of $\Phi_{s,x}$ is positive definite, and $\Phi_{s,x}$ tends to infinity at infinity, since it differs from the average of the distances to the points $u_*(z)$ by at most $\log2$. In particular it has a unique minimum point, which is the unique solution $p$ of
\begin{equation}\label{eq-bary}
\int_{\widetilde N}\nabla\ell_{u_*(z)}(p)\,e^{-s\,d(x,z)}\,dV_g(z)=0.
\end{equation}

For given $x$, the function $d(\cdot,z)$ is smooth near $x$ for all $z\neq x$ outside the cut locus of $x$, which has measure zero, and its gradient has length one. By dominated convergence, the left-hand side of \eqref{eq-bary} is then a $C^1$ function of $x$ and $p$ whose derivative in $p$ is invertible, and by the implicit function theorem $B_s$ is $C^1$. It is equivariant because $u_*$ is equivariant and the deck transformations of $\widetilde N$ and $\widetilde M$ are isometries.
\end{proof}

\subsection{The volume stretch of barycentre maps}

To estimate $dB_s$, for $x\in\widetilde N$, $p=B_s(x)$, $V\in T_p\widetilde M$ and $w\in T_x\widetilde N$ we put
\begin{equation*}
H_{s,x}(V)=\int_{\widetilde N}\langle\nabla\ell_{u_*(z)}(p),V\rangle^2\,d\nu_{s,x}(z),\qquad H'_{s,x}(w)=\int_{\widetilde N}\langle\nabla_xd(x,z),w\rangle^2\,d\nu_{s,x}(z).
\end{equation*}
The gradients in the first integral have length less than one, while those in the second have length one almost everywhere. For orthonormal vectors $v_1,\ldots,v_n$ at $p$ and an orthonormal basis $e_1,\ldots,e_n$ at $x$ we then have
\begin{equation}\label{eq-HH}
\sum_{a=1}^nH_{s,x}(v_a)<1\qquad\text{and}\qquad\sum_{a=1}^nH'_{s,x}(e_a)=1.
\end{equation}
Differentiating \eqref{eq-bary} in the direction of $w$ gives
\begin{equation*}
\Hess\Phi_{s,x}(dB_s(w),V)=s\int_{\widetilde N}\langle\nabla\ell_{u_*(z)}(p),V\rangle\langle\nabla_xd(x,z),w\rangle\,d\nu_{s,x}(z).
\end{equation*}
If $V$ and $w$ are unit vectors with $dB_s(w)=\lambda V$ and $\lambda\geq0$, then using \eqref{eq-hess-ell} on the left-hand side and the Cauchy--Schwarz inequality on the right-hand side we obtain
\begin{equation}\label{eq-bary-direction}
\lambda\left(1-H_{s,x}(V)\right)\leq s\sqrt{H_{s,x}(V)\,H'_{s,x}(w)}.
\end{equation}

Note that $\lambda$ can only be large if $H_{s,x}(V)$ is close to one. In this case $H_{s,x}$ is close to zero in all directions perpendicular to $V$ by \eqref{eq-HH}, and the other singular values of $dB_s$ are small by \eqref{eq-bary-direction}. To make this precise we multiply the inequalities \eqref{eq-bary-direction} for the $n$ principal directions of $dB_s$ and use the following inequality of Besson, Courtois and Gallot.

\begin{lem}\label{lem-algebraic}
Let $n\geq3$, and let $0\leq x_a<1$ for $a=1,\ldots,n$, with $\sum_ax_a\leq1$. Then
\begin{equation}\label{eq-algebraic}
\prod_{a=1}^n\frac{\sqrt{x_a}}{1-x_a}\leq\left(\frac{\sqrt n}{n-1}\right)^n,
\end{equation}
and if the left-hand side tends to the right-hand side along a sequence, then each $x_a$ tends to $\frac1n$.
\end{lem}

\begin{proof}
Each factor is an increasing function of $x_a$, so we can assume that $\sum_ax_a=1$. In this case the inequality is proved in Appendix~B of \cite{BCG1995}, where it is also shown that equality holds only if $x_a=\frac1n$ for all $a$.

For the last statement we only have to exclude that one of the $x_a$ tends to one, as the left-hand side is continuous where all of them are less than one. If $x_1=1-\varepsilon$, then the sum of the other $x_a$ is at most $\varepsilon$, and by the arithmetic--geometric mean inequality the left-hand side is at most
\begin{equation*}
\frac1\varepsilon\left(\frac\varepsilon{n-1}\right)^{(n-1)/2}(1-\varepsilon)^{1-n}.
\end{equation*}
As $\varepsilon\to0$, this tends to zero if $n\geq4$ and to $\frac12$ if $n=3$. In the latter case the right-hand side of \eqref{eq-algebraic} is $\frac{3\sqrt3}8>\frac12$.
\end{proof}

Note that for $n=2$ the left-hand side of \eqref{eq-algebraic} is unbounded.

\begin{lem}\label{lem-jacobian}
For $s>n-1$, the volume stretch of $B_s$ is at most $\left(\frac s{n-1}\right)^n$. Furthermore, if $s_j\to n-1$ and the volume stretch of $B_{s_j}$ at $x_j\in\widetilde N$ tends to one, then all singular values of $dB_{s_j}$ at $x_j$ tend to one.
\end{lem}

\begin{proof}
We choose orthonormal vectors $e_a$ at $x$ and $v_a$ at $B_s(x)$ with $dB_s(e_a)=\lambda_av_a$ and $\lambda_a\geq0$. Multiplying \eqref{eq-bary-direction} over $a$ and using \eqref{eq-HH}, Lemma~\ref{lem-algebraic} and the arithmetic--geometric mean inequality, we obtain
\begin{equation*}
\prod_a\lambda_a\leq s^n\left(\prod_aH'_{s,x}(e_a)\right)^{1/2}\prod_a\frac{\sqrt{H_{s,x}(v_a)}}{1-H_{s,x}(v_a)}\leq s^nn^{-n/2}\left(\frac{\sqrt n}{n-1}\right)^n=\left(\frac s{n-1}\right)^n.
\end{equation*}
If $s=s_j\to n-1$ and the left-hand side tends to one, then both products on the right-hand side tend to their largest possible values, which can only happen if all $H_{s,x}(v_a)$ and $H'_{s,x}(e_a)$ tend to $\frac1n$. From \eqref{eq-bary-direction} we then see that $\limsup\lambda_a\leq1$ for each $a$, and since the product of the $\lambda_a$ tends to one, so does each of them.
\end{proof}

Since the map $B_s$ is only $C^1$, we also need the following, where $\Vc(f)$ is defined as before.

\begin{lem}\label{lem-lipschitz}
If $f:N\to M$ is a Lipschitz map homotopic to $F$, then $\Vmin(F)\leq\Vc(f)$.
\end{lem}

\begin{proof}
By the usual mollification argument, using an embedding of a neighbourhood of $f(N)$ in a Euclidean space, there are smooth maps $f_k$ that converge to $f$ uniformly, whose differentials are uniformly bounded and converge to $df$ almost everywhere after passing to a subsequence. The volume stretch is a continuous function of $f$ and $df$, so $\Vc(f_k)\to\Vc(f)$ by dominated convergence. This proves the lemma, as $f_k$ is homotopic to $f$ for $k$ sufficiently large.
\end{proof}

We now take a sequence $s_j\in(n-1,n]$ with $s_j\to n-1$ and write $B_j=B_{s_j}$. Each $B_j$ descends to a $C^1$ map from $N$ to $M$ that is homotopic to $F$, and by Lemma~\ref{lem-lipschitz} and \eqref{eq-equality} this map satisfies $\Vc(B_j)\geq\Vol_g(N)$. That is, the volume stretch of $B_j$ is at least one on average, while by Lemma~\ref{lem-jacobian} it is at most $\left(\frac{s_j}{n-1}\right)^n$ everywhere, which tends to one. This means that, after passing to a subsequence, the volume stretch of $B_j$ tends to one almost everywhere, and by Lemma~\ref{lem-jacobian} so do all singular values of $dB_j$.

\subsection{Targets that are not compact}

To pass to the limit $j\to\infty$, we need to know that the maps $B_j$ have images in a fixed compact set. If $M$ is closed there is nothing to show, and the reader interested in that case can skip this subsection. When $M$ is not compact, a sequence of maps could move off to infinity while remaining in the same homotopy class, as is possible for a map into the end of a hyperbolic manifold with a cusp. However, moving such a map further into the cusp makes its volume arbitrarily small, and we now show that this is what happens in general.

The idea is to compare a map $u$ with the fixed map $u_*$. If the two are far apart, then because $K_h\leq-1$ the geodesics between them come close to each other near their midpoints, in the directions perpendicular to them. This only leaves out one direction, so the map that sends $x$ to the midpoint of the geodesic from $u_*(x)$ to $u(x)$ has small volume.

\begin{lem}\label{lem-ends}
Suppose that $\Vmin(F)>0$. Then for all $r,C>0$ there is a constant $C'$ such that every equivariant map $u:\widetilde N\to\widetilde M$ with
\begin{equation*}
d(u(x),u(x'))\leq C\qquad\text{whenever }d(x,x')<r
\end{equation*}
satisfies $d(u(x),u_*(x))\leq C'$ for all $x\in\widetilde N$.
\end{lem}

\begin{proof}
We first replace $u$ by a smooth map $\bar u$ with a bound on its differential, by averaging over small balls. Let $\chi_i$ be a partition of unity on $\widetilde N$, lifted from a finite one on $N$, such that each $\chi_i$ is supported in the ball of radius $r$ about a point $x_i$, and let $\bar u(x)$ be the minimum point of
\begin{equation*}
\frac12\sum_i\chi_i(x)\,d(\cdot,u(x_i))^2.
\end{equation*}
As in the proof of Lemma~\ref{lem-start}, the Hessian of this function is at least $h$, and with the points $x_i$ chosen equivariantly it follows that $\bar u$ is well defined, smooth and equivariant. The gradient of the function has length at most $C$ at $u(x)$ and vanishes at $\bar u(x)$, so the lower bound on the Hessian implies $d(u(x),\bar u(x))\leq C$. Differentiating the equation for the minimum point with respect to $x$, we then see that $|d\bar u(e)|\leq L$ for every unit vector $e$, where $L$ depends on $C$ and the functions $\chi_i$ but not on $u$. We can choose $L$ such that $|du_*(e)|\leq L$ as well.

Now let $l(x)$ be the distance from $u_*(x)$ to $\bar u(x)$, and let $\widehat u(x)$ be the midpoint of the geodesic between them. The map $\widehat u$ is smooth and equivariant, and descends to a map from $N$ to $M$ that is homotopic to $F$. If $e$ is a unit vector at a point $x$ with $l(x)>0$, then $d\widehat u(e)$ is the value at the midpoint of the Jacobi field $J$ along this geodesic with the values $du_*(e)$ and $d\bar u(e)$ at the end points. The component of $J$ tangential to the geodesic is linear in the arc length, and is therefore at most $L$ in absolute value. For the length $q$ of the perpendicular component of $J$, the Jacobi equation and $K_h\leq-1$ imply $q''\geq q$ where $q>0$, by the same calculation as in \eqref{eq-jacobi}. Comparing $q$ with the solution of $q''=q$ that has the same values at the end points, we obtain
\begin{equation*}
q\leq\frac L{\cosh(l(x)/2)}
\end{equation*}
at the midpoint. The tangential component of $d\widehat u(e)$ vanishes for $e$ in a subspace of dimension at least $n-1$, and it follows that the volume stretch of $\widehat u$ at $x$ is at most $2L^n\cosh(l(x)/2)^{1-n}$.

The function $l$ descends to $N$, where it has Lipschitz constant at most $2L$. If the maximum of $l$ could be arbitrarily large for different maps $u$, then the same would be true for its minimum, and the volume of $\widehat u$ would be arbitrarily small. This is impossible because $\Vmin(F)>0$. Therefore, $l$ is bounded by a constant that does not depend on $u$, and the lemma follows from $d(u(x),u_*(x))\leq l(x)+C$.
\end{proof}

\subsection{A uniform bound on the differentials}

We also need to control $dB_j$ on the small set where the singular values are not close to one.

\begin{lem}\label{lem-dB-bound}
The largest singular value of $dB_j$ is bounded on $\widetilde N$ by a constant that does not depend on $j$.
\end{lem}

\begin{proof}
It is enough to consider $j$ sufficiently large, as each $B_j$ is $C^1$ and equivariant. By \eqref{eq-bary-direction} we have to show that $H_{s_j,x}(V)$ is bounded away from one, for all $x\in\widetilde N$ and all unit vectors $V$ at $B_j(x)$. We first show this on the set $\widetilde N_j\subset\widetilde N$ where all singular values of $dB_j$ are at least $\frac12$, and then use that every point of $\widetilde N$ is close to $\widetilde N_j$ if $j$ is large.

Let $x\in\widetilde N_j$, let $V$ be a unit vector at $B_j(x)$, and choose a unit vector $w$ at $x$ such that $dB_j(w)$ is perpendicular to $V$. Then $dB_j(w)=\lambda v$, where $\lambda\geq\frac12$ and $v$ is a unit vector perpendicular to $V$, and \eqref{eq-bary-direction} implies
\begin{equation*}
\frac12\left(1-H_{s_j,x}(v)\right)\leq n\sqrt{H_{s_j,x}(v)}.
\end{equation*}
In particular, $H_{s_j,x}(v)\geq\delta$ with $\delta=\frac1{16n^2}$, and by \eqref{eq-HH} we conclude that
\begin{equation}\label{eq-bary-gap}
H_{s_j,x}(V)\leq1-\delta\qquad\text{for all }x\in\widetilde N_j\text{ and all unit vectors }V\text{ at }B_j(x).
\end{equation}

Next we show that there are constants $r_0>0$ and $C_n$, depending only on $n$, such that
\begin{equation}\label{eq-propagate}
d(B_j(x),B_j(x'))\leq C_n\,d(x,x')\qquad\text{for }x\in\widetilde N_j\text{ and }d(x,x')<r_0.
\end{equation}
Let $c(\theta)$, $\theta\in[0,l]$, be the unit speed geodesic from $B_j(x)$ to $B_j(x')$, and for $z\in\widetilde N$ let $\eta_z(\theta)$ be the derivative of $\ell_{u_*(z)}(c(\theta))$. By \eqref{eq-hess-ell} we have $\eta_z'\geq1-\eta_z^2$. Since $|\eta_z|<1$, it follows that $\eta_z$ is increasing and that
\begin{equation*}
\eta_z(\theta)^2-\eta_z(0)^2\leq2\left(\eta_z(\theta)-\eta_z(0)\right)\leq2\left(\eta_z(l)-\eta_z(0)\right).
\end{equation*}
Integrating $\eta_z'\geq1-\eta_z^2$ from $0$ to $l$, we therefore have
\begin{equation*}
l\left(1-\eta_z(0)^2\right)\leq(1+2l)\left(\eta_z(l)-\eta_z(0)\right).
\end{equation*}

When we integrate this inequality with respect to $\nu_{s_j,x}$, the integral of $\eta_z(0)$ is zero, since $B_j(x)$ is the minimum point of $\Phi_{s_j,x}$, and the integral of $\eta_z(0)^2$ is $H_{s_j,x}(c'(0))\leq1-\delta$. Similarly, the integral of $\eta_z(l)$ with respect to $\nu_{s_j,x'}$ is zero. Together with \eqref{eq-ratio} this implies
\begin{equation*}
\delta l\leq(1+2l)\int_{\widetilde N}\eta_z(l)\,\left(d\nu_{s_j,x}-d\nu_{s_j,x'}\right)(z)\leq(1+2l)\left(e^{2n\,d(x,x')}-1\right).
\end{equation*}
If $d(x,x')$ is sufficiently small, depending only on $n$, then we can absorb the term with $2l$ on the left-hand side. This bounds $l$ by a multiple of $d(x,x')$, and \eqref{eq-propagate} follows.

Recall that the singular values of $dB_j$ tend to one almost everywhere, so the volume of the part of $N$ that is not covered by $\widetilde N_j$ tends to zero. In particular, for $j$ large this part cannot contain a ball of a given radius. That is, every point of $\widetilde N$ lies within distance $\varepsilon_j$ of $\widetilde N_j$, where $\varepsilon_j\to0$. For $d(x,x')<\frac12r_0$ and $j$ sufficiently large we then have
\begin{equation*}
d(B_j(x),B_j(x'))\leq C_n\left(d(x,x')+2\varepsilon_j\right),
\end{equation*}
by applying \eqref{eq-propagate} twice. By Lemma~\ref{lem-ends} and $\Vmin(F)>0$, the images under the maps $B_j$ of a compact set in $\widetilde N$ lie in a compact set in $\widetilde M$ that does not depend on $j$.

Now let $x'$ be a point in a compact set whose translates cover $\widetilde N$, and let $x\in\widetilde N_j$ with $d(x,x')\leq\varepsilon_j$. The geodesic from $B_j(x)$ to $B_j(x')$ has length at most $C_n\varepsilon_j$ and lies in a compact set that does not depend on $j$. By \eqref{eq-hess-upper}, if $V$ is a parallel unit vector field along this geodesic then $\langle\nabla\ell_y,V\rangle$ changes by at most $C\varepsilon_j$, for every $y\in\widetilde M$. Furthermore, the density of $\nu_{s_j,x'}$ with respect to $\nu_{s_j,x}$ is at most $e^{2n\varepsilon_j}$ by \eqref{eq-ratio}, and we conclude that
\begin{equation*}
H_{s_j,x'}(V)\leq H_{s_j,x}(V)+C\varepsilon_j\leq1-\frac\delta2
\end{equation*}
for $j$ sufficiently large, by \eqref{eq-bary-gap}. By equivariance the same is true at every point of $\widetilde N$, which completes the proof.
\end{proof}

\subsection{Rigidity}\label{sec-rigidity}

Now we are finally in a position to prove the equality statement of Theorem~\ref{thm-main}. By Lemma~\ref{lem-dB-bound} the maps $B_j$ have a common Lipschitz constant, and by Lemma~\ref{lem-ends} and $\Vmin(F)>0$ their images lie in a fixed compact subset of $M$. After passing to a subsequence, they converge uniformly to a Lipschitz map $B:N\to M$, which is homotopic to $F$. We show that $B$ is a totally geodesic isometric immersion.

The differentials $dB_j$ converge to $dB$ weakly in $L^2$, and the largest singular value is a convex function of the differential. Since the largest singular value of $dB_j$ is bounded independently of $j$ and tends to one almost everywhere, it follows that the singular values of $dB$ are at most one almost everywhere. In particular, $\Vc(B)\leq\Vol_g(N)$. On the other hand, we have $\Vc(B)\geq\Vmin(F)=\Vol_g(N)$ by Lemma~\ref{lem-lipschitz} and \eqref{eq-equality}, and therefore all singular values of $dB$ are equal to one almost everywhere.

This does not yet mean that $B$ is an immersion, since for example a Lipschitz map with this property could fold $N$ along a hypersurface.

To exclude this, we show that $B$ minimises the integral of $|df|^n$ among all Lipschitz maps $f$ homotopic to $F$. Indeed, $|df|^2$ is the sum of the squares of the singular values of $df$, and by the arithmetic--geometric mean inequality $|df|^n$ is at least $n^{n/2}$ times the volume stretch of $f$. Using Lemma~\ref{lem-lipschitz} once more, we obtain
\begin{equation}\label{eq-n-energy}
\int_N|df|^n\,dV_g\geq n^{n/2}\,\Vc(f)\geq n^{n/2}\,\Vol_g(N)=\int_N|dB|^n\,dV_g,
\end{equation}
where the last equality follows from $|dB|^2=n$. If $V$ is a Lipschitz vector field along $B$, then we can take $f=\exp_B(\theta V)$ in \eqref{eq-n-energy}, and differentiating at $\theta=0$ gives
\begin{equation*}
0=\int_N|dB|^{n-2}\langle dB,\nabla V\rangle\,dV_g=n^{(n-2)/2}\int_N\langle dB,\nabla V\rangle\,dV_g.
\end{equation*}
That is, $B$ is a weak solution of the harmonic map equation $\mathrm{div}(dB)=0$. In local coordinates this equation is
\begin{equation*}
\Delta B^\alpha=-g^{ij}\,\Gamma^\alpha_{\beta\gamma}(B)\,\partial_iB^\beta\partial_jB^\gamma,
\end{equation*}
where the right-hand side is bounded, and by elliptic regularity $B$ is smooth.

It follows that $B$ is an isometric immersion, which is minimal because it is harmonic. By \eqref{eq-scal-bound}, the Gauss equation and $K_h\leq-1$ we then have
\begin{equation*}
-n(n-1)\leq\scal_g=\sum_{a\neq b}K_h\left(dB(e_a),dB(e_b)\right)-|\mathrm{II}|^2\leq-n(n-1)-|\mathrm{II}|^2
\end{equation*}
for every orthonormal basis $e_a$ of $T_xN$, where $\mathrm{II}$ is the second fundamental form of $B$. We conclude that $\mathrm{II}=0$, that is, $B$ is totally geodesic, and that $K_h(dB(e_a),dB(e_b))=-1$ for $a\neq b$. By the Gauss equation again, $g$ has sectional curvature $-1$.

\subsection{The converse}\label{sec-converse}

Conversely, suppose that $g$ has sectional curvature $-1$ and that $F$ is homotopic to a totally geodesic isometric immersion $\phi$. Then $\Vc(\phi)=\Vol_g(N)$, and we have to show that $\Vc(f)\geq\Vol_g(N)$ for every smooth map $f$ homotopic to $F$. We do this by projecting $f$ to the image of $\phi$ on the universal covers.

An equivariant lift $\widetilde\phi:\widetilde N\to\widetilde M$ of $\phi$ maps geodesics to geodesics, and since all geodesics in $\widetilde M$ are minimising, it is an isometric embedding with closed and convex image. The nearest-point projection $\pi$ from $\widetilde M$ onto $\widetilde\phi(\widetilde N)$ does not increase distances (Proposition~II.2.4 of \cite{BridsonHaefliger1999}) and commutes with the deck transformations $\varrho(\gamma)$, which preserve $\widetilde\phi(\widetilde N)$.

If $\widetilde f$ is an equivariant lift of $f$, then the map $\widetilde\phi^{-1}\circ\pi\circ\widetilde f$ commutes with the deck transformations of $\widetilde N$ and descends to a Lipschitz map $\psi:N\to N$ that is homotopic to the identity by a geodesic homotopy. At almost every point we have $|d\psi(v)|\leq|df(v)|$ for every tangent vector $v$, so $\Vc(\psi)\leq\Vc(f)$. By the area formula (Theorem~3.2.3 of \cite{Federer1969}), $\Vc(\psi)$ is the integral over $q\in N$ of the number of points in $\psi^{-1}(q)$, which is at least one since $\psi$ has degree one modulo two and is therefore onto. It follows that
\begin{equation*}
\Vc(f)\geq\Vc(\psi)\geq\Vol_g(N).
\end{equation*}
This completes the proof of Theorem~\ref{thm-main}.

\section{Further consequences}\label{sec-corollaries}

We conclude with some consequences of Theorem~\ref{thm-main} and its corollaries, with an example that shows why we assume $n\geq3$, and with some further questions.

\subsection{A pointwise volume comparison}

By \eqref{eq-key}, the map $F$ in Theorem~\ref{thm-main} is homotopic to maps whose volume stretch is at most $1+\varepsilon$ everywhere, for any $\varepsilon>0$. In fact, a bound for the average of the volume stretch over $N$ always leads to a pointwise bound, since by reparametrising $N$ we can make the maximum of the volume stretch of a given map arbitrarily close to its average. Specifically, for every continuous map $F:N\to M$ we have
\begin{equation}\label{eq-pointwise}
\inf\left\{\sup_N\left(\det\left((df)^*df\right)\right)^{1/2}:f\text{ smooth and homotopic to }F\right\}=\frac{\Vmin(F)}{\Vol_g(N)}.
\end{equation}

Integrating over $N$, we see that the left-hand side of \eqref{eq-pointwise} is at least the right-hand side. For the other inequality, let $f$ be a smooth map homotopic to $F$ and let $\varepsilon>0$. The function $a=\left(\det\left((df)^*df\right)+\varepsilon^2\right)^{1/2}$ is smooth and positive, with mean value $\overline a$ over $N$ at most $\Vc(f)/\Vol_g(N)+\varepsilon$. By a theorem of Moser \cite{Moser1965} (for which $N$ need not be orientable, since the argument only uses densities), there is a diffeomorphism $\psi$ of $N$, isotopic to the identity, such that $\psi^*(a\,dV_g)=\overline a\,dV_g$. The volume stretch of $f\circ\psi$ is then at most $(a\circ\psi)\,|\det(d\psi)|=\overline a$, and letting $\varepsilon\to0$ and taking the infimum over $f$ we obtain \eqref{eq-pointwise}.

Under the hypotheses of Theorem~\ref{thm-main}, this and the equality statement show that $F$ is homotopic to a smooth map whose volume stretch is at most one everywhere, and less than one everywhere unless $g$ is hyperbolic and $F$ is homotopic to a totally geodesic isometric immersion. This is the form of the conclusion in the real Schwarz lemma of Besson, Courtois and Gallot, with the lower bound on the Ricci curvature replaced by one on the scalar curvature.

Note that a volume-decreasing map need not decrease lengths.

\subsection{The dimension restriction}\label{sec-surfaces}

The proof of \eqref{eq-main} also applies when $n=2$, where the step with three distinct labels in the proof of Lemma~\ref{lem-identity} is not needed. However, the characterisation of equality, for which we used that $n\geq3$ in Lemma~\ref{lem-algebraic}, is false for $n=2$. To see this, let $(N,g)$ be a closed oriented hyperbolic surface, take $(M,h)=(N,g)$, and let $F$ be a Dehn twist about a simple closed curve that is not contractible. Since $F$ is a diffeomorphism, we have $\Vc(F)=\Vol_g(N)$ by a change of variables, and as every map homotopic to $F$ has degree one, it follows that $\Vmin(F)=\Vol_g(N)$. A local isometry homotopic to $F$ would be an isometry of $(N,g)$, which is impossible because the isometry group of a closed hyperbolic surface is finite and no nontrivial power of $F$ is homotopic to the identity.

The area of the image of any map homotopic to $F$ is also at least $\Vol_g(N)$, as maps of degree one are onto. It follows that for $n=2$ the strict inequality in Conjecture~90 of \cite{Gromov2017} fails for the volume of the image as well.

\subsection{Volume bounds and the Yamabe invariant}\label{sec-yamabe}

Taking $g$ hyperbolic in Corollary~\ref{cor-schoen}, we recover the fact that the hyperbolic metric has the largest volume among metrics with $K_h\leq-1$, which also follows from the real Schwarz lemma (Theorem~2.2 of \cite{Gallot1998}).

Note that rescaling a metric with $\scal_g\geq0$ by a small constant preserves \eqref{eq-scal-bound} and makes the volume arbitrarily small. It follows from Corollary~\ref{cor-schoen} that a closed manifold admitting a metric of negative sectional curvature carries no metric of nonnegative scalar curvature. This is consistent with the fact that such manifolds are enlargeable and therefore carry no metric of positive scalar curvature, by the work of Gromov and Lawson \cite{GromovLawson1983} in the spin case and of Cecchini and Schick \cite{CecchiniSchick2018} in general, the latter using the minimal hypersurface methods of Schoen and Yau \cite{SchoenYau2017}.

Similarly, Gromov notes after Conjecture~91 of \cite{Gromov2017} that for $n\geq4$ it is not known whether an $n$-manifold with a metric $g_0$ of negative curvature can carry metrics $g$ with a fixed lower bound on the scalar curvature and with $g\leq\varepsilon g_0$ for arbitrarily small $\varepsilon>0$. For closed manifolds this is not possible, since after rescaling $g$ and $g_0$, Corollary~\ref{cor-schoen} provides a lower bound for the volume of $g$.

Corollary~\ref{cor-schoen} also determines the Yamabe invariant of a closed hyperbolic manifold $(M,\mathring g)$, which is the supremum of the Yamabe constants of all conformal classes on $M$. Recall that $M$ carries no metric of nonnegative scalar curvature. Therefore every conformal class contains a metric $\widehat g$ with $\scal_{\widehat g}=-n(n-1)$, in terms of which its Yamabe constant is $-n(n-1)\Vol_{\widehat g}(M)^{2/n}$ (see \cite{LeeParker1987}). By Corollary~\ref{cor-schoen} this is largest for the conformal class of $\mathring g$, and up to diffeomorphism only for this class. That is, the Yamabe invariant of $M$ is $-n(n-1)\Vol_{\mathring g}(M)^{2/n}$. For this relation between Schoen's conjecture and the Yamabe invariant, see \cite{Schoen1989} and the appendix of \cite{Yuan2021}.

Theorem~\ref{thm-einstein} has the same consequence for Einstein metrics. That is, if $M^n$ is a closed manifold, $n\geq3$, and $h$ satisfies \eqref{eq-einstein-target}, then the Yamabe invariant of $M$ is $-n(n-1)\Vol_h(M)^{2/n}$, and it is attained by the conformal class of $h$.

Corollary~\ref{cor-degree} also determines the Yamabe invariant of some connected sums. Let $(M^n,\mathring g)$, $n\geq3$, be a closed connected oriented hyperbolic manifold, and let $M'$ be a closed connected oriented manifold of the same dimension with nonnegative Yamabe invariant. For $n\geq5$ this includes every closed simply connected manifold \cite{Petean2000}. Collapsing $M'$ to a point, we obtain a map from $M\#M'$ to $M$ of degree one, and by the same argument as above the Yamabe invariant of $M\#M'$ is at most that of $M$. The opposite inequality is due to Kobayashi \cite{Kobayashi1987} (see also Theorem~1 of \cite{PeteanYun1999}), so the two are equal.

Similarly, there is a map from $M\#M$ to $M$ of degree two, which collapses the neck to a point and identifies the two copies of $M$. It follows in the same way that the Yamabe invariant of $M\#M$ is $-n(n-1)\left(2\Vol_{\mathring g}(M)\right)^{2/n}$. However, no conformal class attains this value. Otherwise $M\#M$ would carry a hyperbolic metric by the equality statement in Corollary~\ref{cor-degree}, which is impossible because its universal cover is not contractible.

The comparison with metrics of constant scalar curvature in a conformal class also leads to a version of the volume comparison without any assumption on $g$. We write $\scal_g^-=\max\{-\scal_g,0\}$ for the negative part of the scalar curvature.

\begin{cor}\label{cor-integral}
Let $(N^n,g)$ be a closed connected Riemannian manifold, $n\geq3$, and let $(M,h)$ be as in Theorem~\ref{thm-main} or as in Theorem~\ref{thm-einstein}. Then every continuous map $F:N\to M$ satisfies
\begin{equation}\label{eq-integral}
\Vmin(F)\leq\int_N\left(\frac{\scal_g^-}{n(n-1)}\right)^{n/2}dV_g.
\end{equation}
\end{cor}

\begin{proof}
The left-hand side does not depend on $g$, so we can apply \eqref{eq-main} to any metric in the conformal class of $g$. By the solution of the Yamabe problem \cite{LeeParker1987}, there is one with constant scalar curvature. If this constant is nonnegative, then $\Vmin(F)=0$ by rescaling the metric, and there is nothing to prove.

Otherwise there is a function $u>0$ such that $\widehat g=u^{4/(n-2)}g$ has scalar curvature $-n(n-1)$, that is,
\begin{equation*}
-\frac{4(n-1)}{n-2}\Delta u+\scal_g\,u=-n(n-1)\,u^{(n+2)/(n-2)}.
\end{equation*}
We multiply this equation by $u$ and integrate over $N$. Since $u^{2n/(n-2)}dV_g=dV_{\widehat g}$, H\"older's inequality gives
\begin{equation*}
n(n-1)\Vol_{\widehat g}(N)\leq\int_N\scal_g^-\,u^2\,dV_g\leq\left(\int_N\left(\scal_g^-\right)^{n/2}dV_g\right)^{2/n}\Vol_{\widehat g}(N)^{(n-2)/n}.
\end{equation*}
Therefore $\Vol_{\widehat g}(N)$ is at most the right-hand side of \eqref{eq-integral}, and we have $\Vmin(F)\leq\Vol_{\widehat g}(N)$ by Theorem~\ref{thm-main} or Theorem~\ref{thm-einstein}.
\end{proof}

Note that for metrics with $\scal_g\geq-n(n-1)$ the right-hand side of \eqref{eq-integral} is at most $\Vol_g(N)$, so \eqref{eq-integral} is a stronger form of \eqref{eq-main}.

\begin{rem}\label{rem-vr-mass}
Theorem~\ref{thm-main} also implies that the volume-renormalised mass of \cite{DahlKroenckeMcCormick2025} is nonnegative in all dimensions $n\geq3$, for manifolds that are asymptotic to hyperbolic space and have scalar curvature at least $-n(n-1)$. For $n=3$ this was proved by the author in \cite{McCormick2026}, to which we refer for the precise assumptions. The proof there is by gluing a large region of such a manifold into a closed hyperbolic manifold, and the only step that requires $n=3$ is that this does not decrease the volume, which in general follows from Theorem~\ref{thm-main}. However, a more direct proof of the positivity of the volume-renormalised mass in all dimensions is currently in preparation by Dahl, Kr\"oncke and the author \cite{DahlKroenckeMcCormickInPrep}.
\end{rem}

\subsection{Hypersurfaces in $M\times S^1$}\label{sec-hypersurfaces}

Let $(M^n,h)$ be a closed connected oriented hyperbolic manifold, $n\geq3$. Chen and Jin \cite{ChenJin2026} ask whether, for every metric on $M\times S^1$ with scalar curvature at least $-n(n-1)$, the volume of a closed hypersurface homologous to $M\times\{p\}$ is at least $\Vol_h(M)$. They prove this for $n=3$, and for $n\leq6$ they deduce it from an upper bound for Yamabe constants (Conjecture~4.3 of \cite{ChenJin2026}), which now follows from Corollary~\ref{cor-degree}.

Their argument is to consider a hypersurface of least volume in the homology class, which is smooth in these dimensions. The projection to $M$ has degree one on this hypersurface, so there is a component $\Sigma$ on which its degree is not zero. Since $\Sigma$ is stable, the second variation formula and the Gauss equation imply that the Yamabe constant of the induced metric on $\Sigma$ is at least $-n(n-1)\Vol(\Sigma)^{2/n}$. On the other hand, by Corollary~\ref{cor-degree} and the argument for connected sums in Section~\ref{sec-yamabe}, it is at most $-n(n-1)\Vol_h(M)^{2/n}$. Therefore we have $\Vol(\Sigma)\geq\Vol_h(M)$.

In fact, we obtain this bound for $3\leq n\leq10$. For $7\leq n\leq10$ a hypersurface of least volume can have singularities. However, by the work of Chodosh, Mantoulidis and Schulze \cite{CMS2026}, and of the same authors and Wang \cite{CMSW2025} for $n=10$, there are metrics arbitrarily close to the given one for which there is a smooth hypersurface of least volume. If we scale these metrics by constants close to one, then their scalar curvature is again at least $-n(n-1)$, and the argument for $n\leq6$ applies to them. The bound for the given metric follows, since the volume of a fixed hypersurface depends continuously on the metric.

\subsection{Further questions}

There are some natural questions that we do not pursue here. The first is Gromov's conjecture for targets that are Alexandrov spaces. Our proof uses the curvature of $h$ both in the Bochner formula and in the proof that solutions exist, and it is not clear how to do this for singular targets.

The second concerns connected sums of different hyperbolic manifolds, for which there is in general no obvious target of the same dimension. However, Theorem~\ref{thm-main} also allows targets of higher dimension, so one could look for a complete hyperbolic manifold of dimension $n+1$ that contains the summands as totally geodesic hypersurfaces. One would expect the volumes of the summands to add up in the Yamabe invariant, as they do for $M\#M$.

Finally, one can ask about the case of equality for hypersurfaces in $M\times S^1$. Chen and Jin \cite{ChenJin2026} ask whether the metric is then a product, and prove this for $n=3$. For $n\geq11$ the bound itself remains open, since it is not known whether the singularities of a hypersurface of least volume can be avoided by perturbing the metric. For the positive mass theorem and for obstructions to positive scalar curvature, Brendle and Wang \cite{BrendleWang2026} and Bi and Zhu \cite{BiZhu2026} have recently shown how to work with the singularities in all dimensions, and one may hope that their methods also apply here.

\bibliographystyle{abbrv}
\bibliography{Refs}

\end{document}